\documentclass[12pt,a4paper,oneside]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,textwidth=135mm,textheight=202mm,centering,headheight=17pt,headsep=8mm,footskip=11mm]{geometry}
\usepackage{booktabs,array,microtype,fancyhdr,xcolor,tikz}
\usetikzlibrary{arrows.meta,calc}
\usepackage[unicode]{hyperref}
\definecolor{ink}{RGB}{25,46,67}
\definecolor{sea}{RGB}{3,93,91}
\definecolor{rust}{RGB}{151,66,30}
\hypersetup{pdftitle={Sharp charged Penrose inequalities with exterior sources},pdfauthor={David Ganz},pdfsubject={Scalar curvature, mass and charge},pdfcreator={LaTeX},colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\R}{\mathbb R}
\newcommand{\D}{\mathcal D}
\newcommand{\Capa}{\mathcal C}
\newcommand{\Bcal}{\mathcal B}
\newcommand{\Pcal}{\mathcal P}
\newcommand{\F}{\mathcal F}
\newcommand{\Acal}{\mathcal A}
\newcommand{\Sph}{\mathbb S}
\newcommand{\dd}{\,d}
\newcommand{\dv}{\,dV}
\newcommand{\da}{\,dA}
\newcommand{\grad}{\nabla}
\newcommand{\eps}{\varepsilon}

\newcommand{\one}{\mathbf 1}
\newcommand{\divg}{\operatorname{div}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\arcsinh}{\operatorname{arsinh}}
\newcommand{\arccosh}{\operatorname{arcosh}}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\scal}{\operatorname{Scal}}
\newcommand{\vol}{\operatorname{vol}}

\newcommand{\gflat}{g_{\mathrm{eucl}}}
\newcommand{\Arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\,#1}}
\title{\color{ink}\bfseries Sharp charged Penrose inequalities\\ with exterior sources}
\author{David Ganz}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We determine the infimum of ADM mass at fixed enclosing area
and total charge in dimensions three through seven. We consider
one-ended asymptotically flat Riemannian manifolds with compact
boundary of nonpositive mean curvature toward infinity. Write $a$ for the $(n-2)$nd power of the area radius. Under
$R\ge(n-1)(n-2)|E|^2+2(n-1)\lambda|\operatorname{div}E|$,
with $0\le\lambda\le1$, the sharp infimum is
$a/2+Q^2/(2a)$ up to $|Q|=\lambda a$ and
$(1-\lambda^2)a/2+\lambda|Q|$ thereafter. Neither a sign nor a
support condition on the source is required.

We prove the estimate on a double by prescribing different conformal
limits at its ends. A flux identity gives a nonnegative remainder.
At unit source cost the result proves the upper area bound with
noncompact charge density. A capacity estimate excludes extremal
equality, and smooth shells with compact sources disprove the
unrestricted quadratic bound even for a single outermost horizon.

We classify equality outside the largest least-area enclosure and
give the exact infimum and attainment criterion for several fields
with a convex cost on their divergences. A transmission version
allows charged interfaces.
\end{abstract}

\section{The mass problem}\label{intro}
How much of the electric flux measured at infinity can be charged
to a black hole? The answer depends on the cost of producing flux
in the exterior. Even if the cost per unit of charge is one, it
can be cheaper to put the last units very far out than to carry
them all the way from the horizon.

For a round horizon of radius $a$ in dimension three, transporting
a fixed charge $B$ from the horizon to infinity in a
Reissner--Nordstr\"om exterior costs $B^2/(2a)$ above the
uncharged mass $a/2$. The marginal cost is $B/a$. If additional
charge can be introduced at cost $\lambda$ per unit, this suggests
minimizing
\begin{equation}\label{modelopt}
 \frac a2+\frac{B^2}{2a}+\lambda |Q-B|
\end{equation}
over $B$. This reasoning is only a construction heuristic. A
general exterior has no preferred radius, its flux can change
sign many times, and the horizon need not be connected. We prove
that the minimum of \eqref{modelopt} nevertheless gives the exact
answer. In higher dimensions the same formula holds with a
different power of the area radius.

\subsection{Data and normalizations}
Throughout the main theorems put
\[
 3\le n\le7,\qquad N=n-1,\qquad p=n-2,\qquad
 \omega=|\Sph^{n-1}|,\qquad A=\frac{4N}{p}.
\]
Our Laplacian is $\Delta=\divg\grad$. Mean curvature is the
tangential divergence of the specified unit normal. Round spheres
in Euclidean space have mean curvature $N/r$ toward infinity.

Let $(M,g)$ be a smooth connected oriented Riemannian manifold,
complete up to a nonempty smooth compact boundary $\Sigma$.
There is one end. In a chart onto the complement of a Euclidean
ball we assume
\begin{equation}\label{af}
 g-\gflat=O_2(r^{-\tau}),\qquad \tau>p/2,\qquad R_g\in L^1(M).
\end{equation}
Here $r=|x|$ and a subscript $k$ allows up to $k$ coordinate
derivatives, each with one additional power of decay. We require
$H_\Sigma\le0$ toward the end. In particular the hypotheses allow
a minimal boundary. Write $\Acal$ for the least perimeter of an
enclosure of all of $\Sigma$, counting portions on $\Sigma$
itself. The precise definition is given in Section~\ref{hulls}.
Set
\begin{equation}\label{normal}
 a=(\Acal/\omega)^{p/N},\qquad
 m=\frac{1}{2N\omega}\lim_{r\to\infty}
 \int_{S_r}(\partial_i g_{ij}-\partial_j g_{ii})\frac{x^j}{r}
 \da_{\rm eucl}.
\end{equation}
Repeated coordinate indices are summed. This is the ADM
normalization \cite{ADM,Bartnik,Chrusciel}. For an outer minimizing
boundary, $\Acal=|\Sigma|$. We always take the area of the entire
enclosure before raising it to a power.

Let $E$ be a smooth vector field up to the boundary with
$\rho=\divg_g E\in L^1(M)$. Define
\begin{equation}\label{fluxdef}
 Q=\frac1\omega\lim_{r\to\infty}\int_{S_r}
                   \langle E,\nu_g\rangle_g\da_g .
\end{equation}
The normal points to infinity. Integrability of $\rho$ gives the
limit by the divergence theorem, independently of the exhaustion
by homologous spheres. For any such enclosing surface $T$,
\[
 Q=Q(T)+\frac1\omega\int_{\text{outside }T}\rho\dv_g ,
 \qquad Q(T)=\frac1\omega\int_T\langle E,\nu_g\rangle_g\da_g .
\]
In particular all our conclusions about $Q$ concern charge at
infinity. We impose no separate pointwise decay rate on $E$.

\begin{theorem}[Scalar mass law]\label{main}
For $0\le\lambda\le1$ assume
\begin{equation}\label{energy}
 R_g\ \ge\ Np|E|^2+2N\lambda|\rho|.
\end{equation}
Then for every $|c|\le\lambda$,
\begin{equation}\label{support}
 m\ \ge\ cQ+\frac{1-c^2}{2}\,a .
\end{equation}
At fixed $a>0$ and $Q\in\R$ the infimum of the mass is
\begin{equation}\label{law}
 \F_\lambda(a,Q)=
 \begin{cases}
   a/2+Q^2/(2a), & |Q|\le\lambda a,\\[2pt]
   (1-\lambda^2)a/2+\lambda|Q|, & |Q|\ge\lambda a.
 \end{cases}
\end{equation}
Every larger mass occurs with connected strictly outer minimizing
minimal boundary, no other closed minimal hypersurface in the
exterior and compactly supported divergence.
\end{theorem}

\begin{theorem}[Attainment and the exterior]\label{attain}
Equality in \eqref{law}, meaning $m=\F_\lambda(a,Q)$, is possible
exactly when
\[
 |Q|\le\lambda a\quad\text{and}\quad |Q|<a .
\]
For equality data the exterior of the largest enclosure of least
perimeter, including its boundary, is the spatial
Reissner--Nordstr\"om exterior
\begin{equation}\label{RN}
 \begin{split}
 g&=\frac{dr^2}{(1-a/r^p)(1-Q^2/(ar^p))}
          +r^2g_{\Sph^N},\qquad r\ge a^{1/p},\\
 E&=\frac{Q}{r^N}\nu .
 \end{split}
\end{equation}
Here $r$ is area radius and $\nu$ the outward radial unit vector.
At the lower endpoint the metric is read in a regular distance
coordinate. Conversely this exterior realizes equality. If
$\Sigma$ is strictly outer minimizing the description applies to
all of $M$.
\end{theorem}

This last distinction is material. A region between two tied
enclosures has no effect on the mass as seen from infinity. The
theorem makes no identification of the data inside the largest
minimizer. The zero charge model is Schwarzschild. Neither theorem
requires a spin hypothesis.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=3.4cm,y=3.1cm,>=Latex]
 \draw[->,ink] (0,0)--(1.96,0) node[right] {$|Q|/a$};
 \draw[->,ink] (0,0)--(0,2.16) node[above] {$m/a$};
 \draw[ink!35,dashed] (0,.5)--(.08,.5);
 \draw[ink!35,dashed] (1,0)--(1,1)--(0,1);
 \draw[ink!35,dashed] (.55,0)--(.55,.65125);
 \draw[very thick,sea,domain=0:1,samples=50] plot(\x,{.5+.5*\x*\x});
 \draw[very thick,sea] (1,1)--(1.81,1.81);
 \draw[sea,dashed,domain=1:1.73,samples=40] plot(\x,{.5+.5*\x*\x});
 \draw[rust,thick] (.55,.65125)--(1.82,1.34975);
 \fill[rust] (.55,.65125) circle(1.6pt);
 \draw[sea,thick,fill=white] (1,1) circle(1.9pt);
 \node[left] at (0,.5) {$\frac12$};
 \node[left] at (0,1) {$1$};
 \node[below] at (.55,0) {$\lambda$};
 \node[below] at (1,0) {$1$};
 \node[sea,left] at (1.67,1.76) {\small unit cost};
 \node[rust,below] at (1.57,.98) {\small lower cost};
\end{tikzpicture}
\caption{The two infima for unit cost and a smaller positive cost.
The dashed continuation lies above the attainable lower limit.
The smaller-cost transition is attained. The open circle at
unit cost is a limit only.}\label{fig:threshold}
\end{figure}

\subsection{The upper area question}
At $\lambda=1$ equation \eqref{support} implies both
\begin{equation}\label{upper}
 m\ge |Q|,\qquad a\le m+\sqrt{m^2-Q^2}.
\end{equation}
Indeed if $a\le m$ the second assertion is immediate, and if
$a>m$ then $a>|Q|$ and the quadratic branch gives
$(a-m)^2\le m^2-Q^2$. Conversely, under $m\ge |Q|$ the second
inequality gives the quadratic bound when $a\ge |Q|$, since
$m-\sqrt{m^2-Q^2}\le |Q|$. Thus the two assertions in
\eqref{upper} together are equivalent to the optimized supporting
inequalities at unit cost. In fact the first is strict in our
setting.

In three dimensions the assumption is $R\ge2|E|^2+4|\rho|$.
This proves the upper area estimate discussed at the end of
\cite[Section 3.3]{McC}, including noncompact sources subject to
the stated integrability. The quadratic statement in the same
discussion has a different answer. When $|Q|>a$ its proposed
lower bound exceeds $|Q|$ by
\begin{equation}\label{diff}
 \frac{(|Q|-a)^2}{2a}.
\end{equation}
The distinction survives compact support and connectedness. We
give both general approximating families and a single explicit
range of smooth one-ended counterexamples with an interior
outermost minimal sphere in Section~\ref{counter}.

\subsection{Several charges}
Let $E_1,\ldots,E_l$ be fields with the same regularity as $E$,
and let $Q,\rho\in\R^l$ denote respectively their vector of
charges and the vector of divergence functions. For a nonempty
compact convex set $K=-K\subset\overline B_1(0)$ put
\[
  \sigma_K(y)=\max_{b\in K} b\cdot y.
\]
No interior is required. A subspace of charge directions can
therefore carry no source cost.

\begin{theorem}[Convex source costs]\label{multi}
Suppose
\begin{equation}\label{vecenergy}
 R_g\ge Np\sum_{i=1}^l|E_i|^2+2N\sigma_K(\rho).
\end{equation}
The attainable masses at fixed $a,Q$ have infimum
\begin{align}
 \F_K(a,Q)
 &=\frac a2+\max_{b\in K}\left(b\cdot Q-\frac a2|b|^2\right)
 \label{veck}\\
 &=\frac a2+\frac{|Q|^2}{2a}
       -\frac a2\dist(Q/a,K)^2. \notag
\end{align}
Every greater mass occurs. The infimum is attained if and only if
$Q/a\in K$ and $|Q|<a$. Equality determines the exterior as in
Theorem~\ref{attain}, with $Q^2$ replaced by $|Q|^2$ in the
metric and $E_i=Q_i r^{-N}\nu$.
\end{theorem}

Section~\ref{corner} also treats an interface with a jump in
normal electric flux. There the drop in mean curvature pays the
support function of the jump. We assert the inequality at such
interfaces without invoking a charged rigidity statement at a
corner.

\subsection{Main idea}
For a slope $0<c<1$, write $w=\sqrt{1-c^2}$. The two ends of the
double will have conformal factors approaching $1$ and $w$.
The lower bound $u\ge w$ preserves at least $w^2 a/2$ in the
ordinary Penrose inequality. To recover $cQ$ from the mass
change, one would like
\[
 \Delta u=\frac{R}{A}u,\qquad
 \grad u=\frac p2\sqrt{u^2-w^2}\,E
\]
on the region where equality is possible. The first equation
conflicts in general with a global lower obstacle. We switch on
the potential only above the obstacle and integrate a flux whose
electric coefficient vanishes at an intermediate level. A square
then compares the two equations without differentiating $E$
except through its divergence.

There are two sources of lost information. At a contact point of
the obstacle, the flux identity has no scalar curvature term.
A variation vanishing on the horizon recovers that term in
equality. At $c=1$ the second conformal end could degenerate.
A capacity bound on the fixed double controls this limit before
any rigidity argument.

\tableofcontents

\section{Earlier inequalities and the role of charge}\label{earlier}

\subsection{The two area inequalities}
Penrose's argument relates a mass visible from infinity to an
area controlled by gravitational collapse \cite{Penrose}. In
Riemannian geometry the uncharged inequality is due in three
dimensions to Huisken and Ilmanen for a connected horizon
\cite{HI} and to Bray for the general case \cite{Bray}. The
former proof uses inverse mean curvature flow, building on the
monotonicity calculation of Geroch \cite{Geroch} and the work
of Jang and Wald \cite{JW}. The latter replaces motion by an
outward speed with a conformal change of the ambient metric.
Bray and Lee extended the conformal method through dimension
seven \cite{BL}. Their numerical estimate, together with
uncharged rigidity, is the geometric input to this paper.

In dimension three let $r_A=\sqrt{|\Sigma|/(4\pi)}$ for an
outer minimizing horizon. The two inequalities
\[
 m-\sqrt{m^2-Q^2}\le r_A,\qquad
 r_A\le m+\sqrt{m^2-Q^2}
\]
have different geometric content. For example, a stable minimal
two-sphere has, by testing its second variation with the constant
function and using the Gauss equation,
\[
 \int_\Sigma (R+|\mathrm{II}|^2)\da
 \ \le\ 2\int_\Sigma K_\Sigma\da=8\pi .
\]
Thus $R\ge2|E|^2$ implies $|Q(\Sigma)|\le r_A$ by
Cauchy--Schwarz. With a divergence-free field this also bounds
$|Q|$ and supplies the first inequality as soon as $m\ge |Q|$.
In the presence of sources this argument says nothing comparable
about $Q$. Even without sources the sum of several individual
radius bounds has the wrong dependence on total area. See
\cite{DainJRG,DKWY,WY} for area and charge inequalities and the
multiple-hole obstruction.

The general charged inequality for source-free data in dimension
three was established by Khuri, Weinstein and Yamada
\cite{KWY,KWYshort}. Their upper area formulation is particularly
important here. It agrees with the full quadratic mass estimate
on the range where a single charged horizon can carry the flux.
Weinstein and Yamada \cite{WY} showed why an unconditional
extension of the quadratic formulation to several black holes
is untenable. Our examples address a different case. They have
one round outermost minimal sphere, and the charge which
invalidates the quadratic expression is produced outside it.

\subsection{Charges at different surfaces}
Jang's calculation \cite{Jang} explains the electric contribution
to a monotone mass in dimension three. Suppose a smooth connected
inverse mean curvature flow is available and let $q(t)$ denote
its electric flux divided by $4\pi$. Its area radius is
$r(t)=r(0)e^{t/2}$. The scalar term in the Geroch formula gives
for the ordinary Hawking mass
\[
 \frac{d}{dt}m_H(t)
 \ge \frac{r(t)}{32\pi}\int_{\Sigma_t}R\da
 \ge \frac{q(t)^2}{4r(t)} .
\]
In the last step we used $R\ge2|E|^2$ and Cauchy--Schwarz.
If $q(t)$ is constant, integration contributes exactly
$q(0)^2/(2r(0))$. With variable flux one needs information
about the intermediate values to replace $q(t)$ by either
endpoint. No estimate in this paper requires that such a flow
exist.

Khuri, Weinstein and Yamada treated exterior charge in
\cite{KWYext}. McCormick \cite{McC} discusses the energy
hypothesis needed in applying a charged positive mass argument
and proves sign-sensitive estimates. For instance if the charge
added outside a sphere always has the same sign as its initial
charge, a lower bound using the initial charge is natural. It
does not allow one to substitute the larger charge at infinity.
In the opposite direction, if every enclosing flux has magnitude
at least $|Q|$, a lower estimate using $Q$ becomes plausible.
Our hypothesis pays for the size of the source even when positive
and negative densities alternate.

To compare normalizations explicitly, the enhanced condition
in dimension three is
\[
 \tfrac14(R-2|E|^2)\ge |\divg E|.
\]
The factor in front of the absolute divergence matters. On the
spherical shells below it is precisely this term that determines
the slope of the linear part of the optimal mass. For
$\lambda<1$ we obtain no universal bound $m\ge |Q|$ for
arbitrarily large prescribed charges. Indeed the graph of
$\F_\lambda$ then eventually lies strictly below $|Q|$.

\subsection{Mass, capacity and boundary conditions}
The mass--charge inequality has its own history, including
\cite{GH,GHHP,GM,Raulot}. Recent work on the extremal problem for
spacetime data includes \cite{HZ}. Our capacity inequality uses
the presence of a compact inner boundary and the Riemannian
geometry of its double. It does not classify general complete
extremal data or data with cylindrical ends. The capacity here is
the Dirichlet energy for a unit change of potential between
two ends. The uncharged mass--capacity comparison and harmonic
compactification in \cite{Bray,BL} supply context for this choice.
See also \cite{BM,MiaoCap} for geometric estimates using the
capacity of a surface.

The conformal approach of this paper prescribes a continuum of
positive limiting values on the reflected end. A harmonic
compactification would set that value to zero, losing the area
contribution at every slope. By keeping it positive we obtain
the whole family of supporting inequalities from the same
uncharged input. After taking the supremum, the coefficients in
\eqref{modelopt} are forced by that family.

\subsection{Related results and conventions}
Chen and McCormick \cite[Theorem 2.1 and Remark 2.1]{CM}
display a quadratic comparison using $Q_\infty$ under compact
support of the charge density and the enhanced condition.
Section~\ref{counter} compares the hypotheses one at a time.
We do not use that comparison as an input. The statement with
a bound on the charge relative to the area follows here from
\eqref{support}. The counterexamples concern the displayed
smooth comparison with unrestricted total charge. No conclusion
about every quasi-local result in \cite{CM} follows merely from
testing this comparison.

For orientation, the recent spacetime treatments
\cite{OAIthree,OAIhigher} work with source-free fields in their
charged reductions. In particular the conversion of flux into a
decrease of energy in \cite[Section 6]{OAIhigher} is closely
related to the purpose of our flux calculation. There the
auxiliary equation is itself a divergence equation involving
the electric field. Here the equation for the conformal factor
uses scalar curvature, and a separate divergence inequality
retains an explicit cost for the source. Our arguments use only a Riemannian metric
and vector fields, with no second fundamental form of the slice
and no ADM momentum. In dimension three the vector theorem
permits an electric and a magnetic field with their own source
costs. It is an assertion about the displayed Riemannian
constraint, irrespective of further constraints on electric and
magnetic data in a spacetime model.

\section{Least enclosures and folding}\label{hulls}

\subsection{Counting the inner boundary}
For perimeter comparisons attach a compact filling on the inner
side of $\Sigma$ and extend the metric smoothly across the
boundary. One can use a second copy of a compact truncation,
with its outer coordinate sphere capped by a ball, and change
the extended metric away from the gluing collar. Only the
original exterior and the trace of its metric on the gluing
surface enter any area. Denote the filling by $D_0$. An enclosure
is a bounded set of finite perimeter containing $D_0$ up to
null sets. We identify sets equal almost everywhere. Write
$P_g(F)$ for perimeter in the filled manifold and $|D\one_F|_g$
for its perimeter measure. For a positive continuous weight $b$
on $M$ put
\begin{equation}\label{weightedinf}
  I_g(b)=\inf_{F\supset D_0}\int b\dd |D\one_F|_g .
\end{equation}
The perimeter measure is carried by $M$ including $\Sigma$.
We take $\Acal=I_g(1)$. Strict outer minimization means that
$D_0$ is the unique minimizer. Basic facts about perimeter,
including compactness, coarea, and the trace formula for a cut,
can be found in \cite{Giusti,AFP,Maggi}. We give the details
that concern the allowed enclosures.

We use the following truncation principle several times. If a
smooth unit normal $Y$ to the coordinate spheres points outward
and has positive divergence for $r\ge R_0$, cutting an enclosure
at a larger radius cannot increase perimeter. In fact, at almost
every such radius $R$, with $F_R$ the inside portion, the new
area is the area of the trace on $S_R$. By Gauss--Green in the
discarded portion,
\begin{align}
 |F\cap S_R|_g
 &=\int_{\partial^*F\cap\{r>R\}}\langle Y,\nu_F\rangle\da
     -\int_{F\cap\{r>R\}}\divg Y\dv \notag\\
 &\le P_g(F,\{r>R\}).\label{cut}
\end{align}
Here $\partial^*F$ is the reduced boundary. The inequality is
strict if the discarded portion has positive volume. By
\eqref{af}, $\divg Y=N/r+O(r^{-1-\tau})$.
The same reasoning applies to the weighted perimeter when
$\divg(bY)>0$ there. Alternatively use the unit normal in the
metric $b^{2/N}g$ when $b$ is smooth on the end.

\begin{lemma}[Largest least enclosure]\label{largest}
There is a largest minimizer $D_*$ for $I_g(1)$. Its boundary
$T$ is a smooth compact minimal hypersurface. Each component
either is a component of $\Sigma$ or misses $\Sigma$. The
closure $M_*$ of the exterior of $D_*$ is connected, has one
end and has strictly outer minimizing boundary $T$. In
particular $\Acal=|T|>0$.
\end{lemma}
\begin{proof}
Equation \eqref{cut} localizes a minimizing sequence to a fixed
compact set and localizes every minimizer. Compactness in
$L^1$ and lower semicontinuity give existence. Among all
minimizers maximize the enclosed volume, using the same
compactness. If $F_1,F_2$ minimize, then
\[
 P_g(F_1\cup F_2)+P_g(F_1\cap F_2)
 \le P_g(F_1)+P_g(F_2).
\]
Both sets on the left are eligible. Both minimize, so a volume
maximizer contains each other minimizer. Zero perimeter is
impossible since a function of zero variation on a connected
manifold is constant almost everywhere, whereas the two phases
here contain the filling and a neighborhood of infinity.

For the filled perimeter convention and the minimal-obstacle
case compare \cite[Section 3, in particular Proposition 3.4]{OAIthree}.
For regularity we use the local obstacle regularity theorem for
area minimization, in the form recalled in \cite[Regularity Theorem 1.3(iii)]{HI}. With a smooth obstacle and zero volume
forcing, the minimizing boundary is $C^{1,1}$ at contact and
smooth off the obstacle, with no interior singular set for
$n\le7$. This is a local application on the filled manifold.
The obstacle is the fixed inner region. Its boundary is smooth
even when it has several components. We take the regular
representative of the minimizing region.

At a contact point write the two boundaries as graphs, with
positive height pointing into the exterior. The minimizing
graph lies above the obstacle graph. Its mean curvature toward
the exterior is nonnegative almost everywhere, by taking
outward variations with arbitrary nonnegative test functions.
There is no contribution from a singular second derivative
because the graph is $C^{1,1}$. The lower graph has mean
curvature at most zero by hypothesis. In this orientation the
principal part of mean curvature is the negative of an elliptic
operator on heights. Subtracting the two graph equations, the
nonnegative height difference is a supersolution for a linear
uniformly elliptic operator with bounded lower order terms.
The sign of the zeroth order coefficient can be made suitable
for the minimum principle by decreasing it in the convention
$Lh\le0$. The strong minimum principle gives local coincidence.
Thus contact is both open and closed on any component that
touches. Such a component is minimal by the two signs. Every
free component is minimal by two-sided variations.

A bounded complementary component could be filled, lowering
perimeter. Only the component containing infinity remains. Any
enclosure in that exterior with perimeter $|T|$ or less would,
after adjoining $D_*$, be a minimizer containing $D_*$. The
choice of $D_*$ proves strictness.
\end{proof}

This proof also identifies the infimum over smooth surfaces with
the perimeter infimum. The minimizing boundary is smooth, and a
small outward translation in its collar has area tending to its
area. Thus even if one requires the comparison surface to miss
the original boundary, the infimum is the same. All charges
in \eqref{fluxdef} are unchanged by restriction to $M_*$. The
energy condition is local. For the smooth theorems we can
therefore replace $M$ by $M_*$, and in the equality argument
we do so.

\subsection{Folding a separator}
We first keep the original boundary. Let $D$ be the double made
from two copies $M_+,M_-$ of $M$ with common boundary. Write
$\iota$ for the reflection and $g_0$ for the doubled metric.
In signed normal coordinates it is
\[
 g_0=ds^2+\gamma(|s|),\qquad M_+=\{s\ge0\}
 \quad\text{in the collar}.
\]
This metric is Lipschitz. A separator is the smooth compact
boundary of a region which contains a neighborhood of one end
and misses a neighborhood of the other. We will also use sets
of finite perimeter with these constant end values. There is
no connectedness requirement.

\begin{lemma}[Weighted folding]\label{fold}
If a positive continuous weight $B$ on the double dominates
$b$ on both copies of $M$, every smooth separator $S$ satisfies
\[
 \int_S B\da_{g_0}\ \ge\ I_g(b).
\]
For $B=b=1$ the infimum over smooth separators equals $\Acal$.
\end{lemma}
\begin{proof}
For any smooth function $v$ equal to one near the positive end
and zero near the negative end, form $v_+-v_-$ on the first
copy, where $v_-=v\circ\iota$ there. Its trace is zero on
$\Sigma$ and its end value is one. Hence
\begin{align*}
 \int_D B|\grad v|\dv_{g_0}
 &\ge\int_M b\big(|\grad v_+|+|\grad v_-|\big)\dv_g\\
 &\ge\int_M b|\grad(v_+-v_-)|\dv_g
 \ \ge\ I_g(b).
\end{align*}
For the last inequality apply coarea to levels in $(0,1)$.
At almost every such level the sublevel region contains a collar
of the boundary and is bounded, so adjoining the filling gives
an admissible enclosure. No sign assumption on $v_+-v_-$ away
from these levels is needed.

For a given separator take smooth transitions of its indicator
in a shrinking tubular neighborhood, using any auxiliary smooth
metric to measure signed distance. The weighted variation tends
to the required weighted area by continuity of $B$ and $g_0$,
as is also seen by coarea in the tubular coordinate. In the
opposite direction take a slight outward translation of $T$
from Lemma~\ref{largest} in the positive half. This proves the
last assertion.
\end{proof}

The weight in this lemma will first be constant. Later we use
a localized increase to force a trace condition. The following
compactness observation makes that step quantitative in the
only sense needed here.

\begin{lemma}[Detection of a change at the boundary]\label{detect}
Suppose $\Sigma$ is strictly outer minimizing. Let $b$ be
continuous, $b\ge b_0>0$, with $b=b_0$ off a compact set.
If $b>b_0$ on a nonempty relatively open subset of $\Sigma$,
then $I_g(b)>b_0|\Sigma|$.
\end{lemma}
\begin{proof}
The infimum is attained by \eqref{cut} and lower semicontinuity
of weighted perimeter. Equality in the asserted lower bound
would require an unweighted minimizer. The only one is the
filling. Its perimeter measure is area on $\Sigma$, where the
weight has strictly larger integral.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex]
 \fill[sea!5] (0,-.88) rectangle (4.9,.88);
 \fill[ink!5] (-4.9,-.88) rectangle (0,.88);
 \draw[ink,thick] (-5,1.25) .. controls (-2,1.23) and (-1,.78) .. (0,.78)
 .. controls (1,.78) and (2,1.23) .. (5,1.25);
 \draw[ink,thick] (-5,-1.25) .. controls (-2,-1.23) and (-1,-.78) .. (0,-.78)
 .. controls (1,-.78) and (2,-1.23) .. (5,-1.25);
 \draw[ink,dashed] (0,-.9)--(0,1) node[above] {$\Sigma$};
 \draw[rust,very thick] (.72,.81) .. controls (.4,.2) and (-.9,.38) .. (-.47,-.05)
 .. controls (-.2,-.32) and (.85,-.28) .. (.64,-.81);
 \draw[sea,->] (-2.45,.46) to[bend left=59] node[above] {$\iota$} (2.45,.46);
 \node at (-3.45,-.12) {$M_-$};
 \node at (3.45,-.12) {$M_+$};
 \node at (-3.6,-1.6) {$u\to w$};
 \node at (3.6,-1.6) {$u\to 1$};
 \node[rust] at (.3,-1.55) {separator};
\end{tikzpicture}
\caption{A separator can pass back and forth through the seam.
Subtracting reflected transition functions gives trace zero on
every seam component while retaining a unit change on the
original exterior.}\label{fig:fold}
\end{figure}

\section{Uncharged comparison at one of two ends}\label{neutral}

We record the exact version of uncharged comparison needed for
the conformal deformation. The end assumptions and the use of
a separator rather than a given outermost horizon both matter.
We will apply the estimate before taking a limit in which the
second end can lose its scale.

\subsection{Energy spaces and end estimates}
Let $(X,b)$ be connected and smooth with a compact core and
finitely many ends as in \eqref{af}. At least one end is present.
We allow a compact boundary, imposing zero trace when defining
$\D_0$ as the gradient-norm completion of smooth functions
supported in the interior. With no boundary write $\D$ for this
space. On such a manifold
\begin{equation}\label{sob}
 \|v\|_{2^*}\le C\|\grad v\|_2,\qquad
 2^*=\frac{2n}{p}.
\end{equation}
This estimate persists under uniform metric equivalence, in
particular for the doubles above. To see this, integrate a
compactly supported $v$ along each coordinate ray from infinity.
Cauchy--Schwarz gives
\[
 |v(r,\theta)|^2\le
 \frac{r^{-p}}p\int_r^\infty|\partial_t v(t,\theta)|^2
                        t^{n-1}\dd t.
\]
Consequently the $L^2$ norm on a fixed annulus in one end is
bounded by the full gradient norm. Poincar\'e's inequality on a
connected compact core enlarged to contain that annulus now
bounds the core $L^2$ norm. Use a finite partition on the core
and Euclidean Sobolev on the ends, extending by zero at a
Dirichlet boundary. The derivatives of the partition only cost
the controlled compact $L^2$ term. See \cite{Aubin,Bartnik} for
the general analytic setting.

It is useful that a locally $W^{1,2}$ function in $L^{2^*}$ with
finite Dirichlet integral and the specified zero trace belongs
to this completion. Cut off on $L<r<2L$ on each end. The
squared gradient error due to the cutoff derivative is bounded
by a constant times
\[
 L^{-2}\vol(\{L<r<2L\})^{2/n}
 \left(\int_{L<r<2L}|v|^{2^*}\dv_b\right)^{2/2^*}.
\]
This tends to zero, and compactly supported Sobolev
approximation finishes the argument. In particular truncations
that preserve prescribed constant end data can be used in affine
translates of $\D$.

We use local boundedness for uniformly elliptic divergence
equations, the interior $W^{2,q}$ estimates for Lipschitz
leading coefficients, the corresponding smooth boundary
estimates, and the strong maximum principle in their standard
forms \cite{GT,Evans}. For clarity, rescale $r<|x|<2r$ to unit
size, using the larger annulus $r/2<|x|<4r$ for the data.
If $\Delta_b v=f$, the local boundedness estimate gives
\begin{equation}\label{ann}
 \sup_{r<|x|<2r}|v|
 \le C\big(r^{-p/2}\|v\|_{L^{2^*}(\text{larger annulus})}
         +r^2\|f\|_{L^\infty(\text{larger annulus})}\big).
\end{equation}
For an equation with bounded zeroth order coefficient on the
rescaled annulus, that coefficient may be moved to the left and
the constant allowed to depend on its bound. On fixed compact
charts a uniform bound for $v$ and $f$ with uniformly Lipschitz
metrics gives interior $W^{2,q}$ control for each finite $q>1$.
One first writes the equation in nondivergence form, starting
with the local $W^{2,2}$ estimate by difference quotients and
bootstrapping the bounded first order coefficients by Sobolev
embedding. These estimates use no uniform control of second
derivatives of the metric.

\begin{lemma}[End flux and mass]\label{flux}
Suppose $v>0$ is smooth on an end, $v-1\in L^{2^*}$ there,
and $v$ is harmonic sufficiently far out. Then
$v-1=O_2(r^{-p})$ and
\begin{equation}\label{massformula}
 m(v^{4/p}b)=m(b)-\frac{2}{p\omega}\Phi_b(v),\qquad
 \Phi_b(v)=\lim_{r\to\infty}\int_{S_r}\partial_{\nu_b}v\da_b .
\end{equation}
The formula holds also for $v-1=O_2(r^{-\alpha})$ with
$\alpha>p/2$ if the flux exists.
\end{lemma}
\begin{proof}
Uniform convergence follows from \eqref{ann}. If $0<\eta<\tau$,
\[
 \Delta_b\big(r^{-p}-r^{-p-\eta}\big)
 =-(p+\eta)\eta r^{-n-\eta}+O(r^{-n-\tau}).
\]
Multiples of this positive superharmonic function bound both
signs of $v-1$ outside a sufficiently large sphere, by the
maximum principle using the limits at infinity. Rescaled
interior estimates give the derivative bounds. For the second
derivatives one can use Schauder estimates since the rescaled
metric has uniformly bounded derivatives through order two.
Harmonicity gives a constant flux there.

For the general formula, the linear change of the metric at
infinity is $(4/p)(v-1)\delta_{ij}$ up to a remainder whose
integrated first derivative is
$O(r^{p-2\alpha}+r^{p-\alpha-\tau})$. The contribution of the
linear change to the integrand in \eqref{normal} is
$-(4N/p)\partial_r v$. Replacing the Euclidean flux by the
metric flux costs $O(r^{p-\alpha-\tau})$. This proves
\eqref{massformula}.
\end{proof}

For reference, at an end where the conformal factor tends to a
constant $w>0$, the coordinates $y=w^{2/p}x$ restore the
Euclidean leading term. We use \eqref{massformula} only at an
end with limiting factor one. Other ends need to meet the
asymptotic hypotheses but their masses do not enter the bound.

\subsection{Smooth separators}
\begin{prop}[Two-ended comparison]\label{two}
Suppose $(X,b)$ is smooth, complete, connected, without boundary,
with two ends satisfying \eqref{af} and $R_b\ge0$. Let $s(b)$
be the infimum of areas of smooth compact separators. The mass
at either end satisfies
\begin{equation}\label{sepineq}
 m(b)\ge\frac12\big(s(b)/\omega\big)^{p/N}.
\end{equation}
\end{prop}
\begin{proof}
First suppose $R_b=O(r^{-q})$ with $q>n$ on the ends. Prescribe
the two opposite constant phases outside large coordinate
spheres and minimize perimeter. The cost is finite and the
direct method gives a minimizer. There is no loss in imposing
these constraints. On either end cut the phase that is to
disappear, using \eqref{cut} for the phase or its complement.
In particular one may minimize with the cuts at radius $2L$
and then use the strict inequality in \eqref{cut} to see that
no interface remains beyond $L$, for $L$ sufficiently large.
The minimizer is an unconstrained local perimeter minimizer
near its entire boundary. Regularity for codimension one in
$n\le7$ gives a smooth compact minimal hypersurface
\cite{Giusti,HI,Maggi}.

Any enclosing competitor toward the chosen end still separates
the ends, so the minimizing horizon is outer minimizing there.
The exterior containing the chosen end has no extraneous
bounded component of the same phase, since switching such a
component would lower the area. Apply the Riemannian Penrose
inequality \cite[Theorem 1.3]{BL} to this horizon. Equivalently
one may use its minimal-boundary formulation in the chosen
exterior. No equality case is being used here. This proves
\eqref{sepineq} under the stronger decay.

We supply the approximation that removes the pointwise
hypothesis on $R_b$. It is important that we recover the mass
on a \emph{specified} end. Controlling a sum of the two mass
changes would be insufficient. In each chart truncate the
metric to Euclidean on $L<r<2L$ with a fixed rescaled smooth
cutoff. Thus $b_L=b$ through radius $L$ and $b_L=\gflat$
beyond $2L$. Write $\chi$ for a smooth function with values in
$[0,1]$ that is zero inside $L/2$ and one from $L$ onward, in
both ends. Put
\[
 V_L=\chi R_{b_L}/A,\qquad
 \Delta_{b_L}v_L=V_L v_L,\qquad v_L-1\in\D .
\]
On the annuli supporting $V_L$ the pointwise bound is
$O(L^{-2-\tau})$, by the derivative bounds in \eqref{af}.
Choosing the lesser exponent if the ends differ, we have
\begin{align}
 \|V_L\|_{n/2}&=O(L^{-\tau}),&
 \|V_L\|_{2n/(n+2)}&=O(L^{p/2-\tau}).\label{norms}
\end{align}
All Sobolev constants in \eqref{sob} can be taken uniform.
The bilinear form of $-\Delta_{b_L}+V_L$ on $\D$ is coercive
for large $L$ since the absolute value of the potential term
is at most $C\|V_L\|_{n/2}\|\grad v\|_2^2$. Solving for $v_L-1$
by the Hilbert space existence theorem gives
\[
 \|\grad v_L\|_2+\|v_L-1\|_{2^*}
       \le C\|V_L\|_{2n/(n+2)} .
\]
On the annuli use \eqref{ann} with rescaled potential $L^2 V_L$
and the same potential as the inhomogeneous term for $v_L-1$.
The result is $\sup |v_L-1|=O(L^{-\tau})$ there. Harmonicity
on the complement, uniform convergence to one at infinity for
each $L$, and the maximum principle give the same bound
globally. In particular $v_L$ is positive for large $L$.

The conformal scalar curvature formula gives
\begin{align}
 \scal(v_L^{4/p}b_L)
 &=v_L^{-1-4/p}(-A\Delta_{b_L}v_L+R_{b_L}v_L)\notag\\
 &=v_L^{-4/p}(1-\chi)R_{b_L}\ \ge0.\label{cutscalar}
\end{align}
The sign holds because $b_L=b$ wherever $\chi<1$. The new
metrics are scalar flat near infinity, smooth and uniformly
close in relative norm to $b$. All separator areas are
therefore bounded below by their old values times $1-o(1)$.

Fix an inner sphere in the chosen end. On a neighborhood of
this sphere the equation is harmonic for large $L$, so its
flux tends to zero by the estimates just proved. Integrating
the equation from that sphere to infinity gives
\begin{equation}\label{chosen}
 \Phi_{b_L}(v_L)=\frac1A
 \int_{\text{chosen end}}\chi R_{b_L}\dv_{b_L}+o(1).
\end{equation}
Indeed replacing $v_L$ by one costs $O(L^{p-2\tau})$. The
contribution before radius $L$ tends to zero by integrability.
On the transition annulus, writing $e=b_L-\gflat$, we have
\[
 R_{b_L}\dv_{b_L}
 =\big(\partial_j(\partial_i e_{ij}-\partial_j e_{ii})
       +O(L^{-2-2\tau})\big)\dd x .
\]
This follows by retaining the terms linear in second derivatives
in the coordinate formula for scalar curvature. The error is
bounded by $C(|e||\partial^2 e|+|\partial e|^2)$, including
the replacement of the volume form. The outer linear flux is
zero. The inner one is subtracted and tends to $2N\omega m(b)$
before subtraction. Thus \eqref{chosen} tends to
$-2N\omega m(b)/A$. Since $m(b_L)=0$ and $A=4N/p$,
Lemma~\ref{flux} gives
\[
 m(v_L^{4/p}b_L)\longrightarrow m(b).
\]
Applying the fast-decay case to these metrics and passing to
the limit proves the proposition.
\end{proof}

\section{Conformal comparison across a seam}\label{rough}

A useful way to separate the analytic steps is to solve the
charged problem in the fixed Lipschitz metric. We smooth only
when applying the uncharged inequality. Thus no limiting
argument needs uniform control of second derivatives of a
sequence of smoothed doubles. We give a slightly more general
comparison, since the variation for equality has a jump in
the first normal derivative.

\subsection{A correction with small mass cost}
Let $b_j$ be smooth metrics on a fixed two-ended manifold,
uniformly equivalent to a fixed metric satisfying \eqref{sob}.
Assume they agree with fixed smooth asymptotically flat metrics
on both ends outside a compact set. Suppose their scalar
curvatures are nonnegative off that set and
\[
 \|(R_{b_j})_-\|_{L^q}\longrightarrow0,\qquad q>n,
 \qquad z_-=\max(0,-z).
\]
Take nonnegative smooth $W_j$ supported on a slightly larger
compact set with $AW_j\ge(R_{b_j})_-$ and $\|W_j\|_q\to0$.
For instance one may replace the negative part by a smooth
upper approximation with uniform error tending to zero, then
use a cutoff equal to one on the possible negative set.

\begin{lemma}\label{repair}
There are smooth functions $\psi_j\ge1$, tending to one at
both ends, such that $\psi_j^{4/p}b_j$ has nonnegative scalar
curvature and the mass change on each end tends to zero.
\end{lemma}
\begin{proof}
Solve
\[
 -\Delta_{b_j}\psi_j=W_j\psi_j,\qquad \psi_j-1\in\D .
\]
Uniform Sobolev and $\|W_j\|_{n/2}=o(1)$ give coercivity as in
\eqref{norms} and
\[
 \|\grad\psi_j\|_2+\|\psi_j-1\|_{2^*}
       \le C\|W_j\|_{2n/(n+2)}=o(1).
\]
Testing with the negative part and using coercivity gives
$\psi_j\ge0$. Superharmonicity and the limits at infinity give
$\psi_j\ge1$. The end limits follow as in Lemma~\ref{flux} and
$\psi_j$ is smooth for each fixed $j$ by elliptic regularity.
The scalar curvature of the new metric is
$\psi_j^{-4/p}(R_{b_j}+AW_j)$. On fixed annuli outside the
support of $W_j$, convergence to one holds in $C^1$ by local
harmonic estimates in the fixed metrics. The flux at each end
is the flux at its fixed annulus. Lemma~\ref{flux} proves the
mass assertion. The scalar curvature remains integrable on the
ends because the original scalar measure is multiplied by
$\psi_j^2$ there.
\end{proof}

In this lemma no lower bound for a minimal surface in the
approximating metric needs to be proved by convergence of the
surfaces. The final correction increases every area, so a
uniform lower bound before that correction suffices.

\subsection{The seam comparison}
Consider a smooth exterior with minimal boundary and its double
$(D,g_0)$. For the next lemma take a positive continuous function
$v$ bounded above and below by positive constants. Suppose up
to the seam on each half it is locally $W^{2,q}$ for some
$q>n$, is smooth outside a compact set, and $v^{4/p}g_0$
satisfies \eqref{af} on the ends after constant changes of
scale. In the signed collar impose
\begin{align}
 -A\Delta_{g_0}v+R_{g_0}v&\ge0\quad\text{a.e.\ on each half},
 \label{regsign}\\
 [v_s]:=\partial_s v(0+)-\partial_s v(0-)&\le0.
 \label{jumpsign}
\end{align}
Here $R_{g_0}$ on either half is the ordinary scalar curvature
there. Let $s_v$ be the infimum of separator areas for
$v^{4/p}g_0$.

\begin{prop}[Seam comparison]\label{seam}
With the preceding assumptions the mass of the positive end of
$v^{4/p}g_0$ satisfies
\[
 m_+\ge \tfrac12(s_v/\omega)^{p/N}.
\]
In particular if $v\ge u_0>0$ everywhere then
$m_+\ge u_0^2 a/2$ for $a$ calculated from the original
enclosing area. If $v$ is even, there is the more precise bound
\begin{equation}\label{evenineq}
 m_+\ge \frac12\left(\frac{I_g(v^{2N/p})}{\omega}\right)^{p/N},
\end{equation}
where the function in the infimum is restricted to $M_+$.
\end{prop}
\begin{proof}
We first smooth the base metric in the signed normal coordinate
using a nonnegative even mollifier $\varphi_\eps$ of radius
$\eps$. Convolve the tangential part on a fixed smaller collar,
patching on a still fixed annulus away from zero back to the
original smooth coefficients. Call the result $b_\eps$. It
converges uniformly to $g_0$, has uniformly bounded first
derivatives, and converges smoothly away from the seam. Its
scalar curvature is uniformly bounded on the collar. Indeed for
$ds^2+h(s)$ put $J=h'/2$ and $H=\tr_h J$. The Gauss and normal
variation identities give
\begin{equation}\label{gauss}
 R=R_h-|J|_h^2-H^2-2\partial_s H .
\end{equation}
The only possibly unbounded term is $-\tr_h h''$. The second
derivative of the even extension of $\gamma$ has singular part
$2\gamma'(0+)\delta_0$. Its contraction with $\gamma(0)^{-1}$
vanishes by minimality. On the kernel support the new inverse
metric differs from $\gamma(0)^{-1}$ by $O(\eps)$, enough to
absorb $\|\varphi_\eps\|_\infty=O(\eps^{-1})$.
Tangential derivatives through order two are uniformly bounded.
Consequently the scalar curvatures converge to the ordinary
piecewise scalar curvature in every finite $L^q$ on the collar.

Convolve $v$ in the same coordinate, patching away from the
seam. Denote the result by $v_\eps$. The distributional second
normal derivative has regular part in $L^q$ and singular part
$[v_s]\delta_0$. The first derivatives are bounded on the
collar by the one-sided $W^{2,q}$ bounds. Tangential traces
agree since the values agree, so no other second derivative has
a singular part. In
\[
 -A\Delta_{b_\eps} v_\eps+R_{b_\eps}v_\eps
\]
the contribution $-A[v_s]\varphi_\eps$ is nonnegative. The
rest converges in $L^q$ to the left hand side of
\eqref{regsign}. Indeed the coefficient of $\partial_s^2$ is
one, the ordinary second derivatives converge in $L^q$ after
convolution of their regular parts, and the bounded first order
coefficients converge almost everywhere. The patch derivatives
cost terms tending to zero in $L^q$. This proves convergence of
the negative parts to zero. It also gives uniform convergence
of $v_\eps$ to $v$.

For fixed $\eps$ we may still have only $W^{2,q}$ regularity
in the tangential directions and in the interior. Approximate
$v_\eps$ on a compact set in $W^{2,q}$ by smooth functions,
unchanged outside a larger fixed compact set. The patch to the
unchanged ends is made where $v$ is smooth. The positive lower
bound persists by embedding. With $b_\eps$ fixed, scalar
curvature of this conformal metric varies continuously in
$L^q$ under the approximation. Take the error for each $\eps$
small enough that the negative parts still tend to zero in
$L^q$. The resulting smooth metrics converge uniformly in
relative norm and have the original conformal ends.

Apply Lemma~\ref{repair} and Proposition~\ref{two}. The smooth
metrics before repair have all separator areas at least
$(1-o(1))s_v$ and the repair increases them. Since their masses
converge to $m_+$ this proves the assertion. The constant and
even versions follow by Lemma~\ref{fold} with the area factor
$v^{2N/p}$. In the constant lower bound the power is
$(2N/p)(p/N)=2$.
\end{proof}

The proof is related to the corner smoothing of Miao
\cite{Miao}, to the distributional scalar curvature framework
of Lee and LeFloch \cite{LL}, and to the doubling argument of
Eichmair and Koerber \cite{EK}. We have used the special collar
form to exhibit the favorable singular derivative and the area
bound in the same approximation. A possible unfavorable jump
cannot simply be neglected in this argument.

\section{Two end values and a lower obstacle}\label{obstacle}

We now work on the double of a smooth exterior with minimal
outer minimizing boundary, so $\Acal=|\Sigma|$. Write $R$ for
the piecewise scalar curvature of $g_0$. Extend $E$ to $D$ by
\begin{equation}\label{reflect}
 E_0|_{M_+}=E,\qquad E_0|_{M_-}=-\iota_* E.
\end{equation}
The normal component in the signed coordinate is continuous.
Tangential components can jump. Integrating against the
gradient of a smooth compactly supported function on each half
shows that $\rho_0=\divg_{g_0} E_0$ has no surface measure.
Its ordinary values have opposite signs under reflection.
In particular
\begin{equation}\label{doubleenergy}
 R\ge Np|E_0|^2+2N\lambda|\rho_0|\quad\text{a.e. on }D.
\end{equation}
The field is square integrable by $R\in L^1$. The reflection
sign is essential whenever the normal component on the horizon
is nonzero.

\subsection{The regularized equation}
Fix $0<c<1$ with $c\le\lambda$. Put $w=\sqrt{1-c^2}$ and fix
$0<2\delta<1-w$. Choose a smooth nondecreasing $\beta_\delta$
with values in $[0,1]$, zero for $z\le w$ and one for
$z\ge w+\delta$. Let $\chi_L$ equal one except in the ends
at radius greater than $L$ and vanish beyond $2L$, taking
values in $[0,1]$. It is smooth and constant near the seam.
Consider
\begin{equation}\label{ueqn}
 \Delta_{g_0} u=\chi_L\frac RA\,u\beta_\delta(u),
 \qquad
 u\longrightarrow
 \begin{cases}
 1&\text{on }M_+,\\
 w&\text{on }M_- .
 \end{cases}
\end{equation}
We use weak derivatives on the entire double. Consequently
the traces of the normal derivative agree, without any
boundary data prescribed at the seam.

\begin{lemma}[Uniform estimates]\label{uexist}
Fix a smooth function $v_{\rm ref}$ with values in $[0,1]$
equal to one and zero near the respective infinities, and put
$u_0=w+(1-w)v_{\rm ref}$. There is a unique solution of
\eqref{ueqn} in $u_0+\D$. It satisfies
\begin{align}
 w\le u\le1,\qquad
 \|\grad u\|_2+\|u-u_0\|_{2^*}&\le C,\label{uenergy}\\
 \|u\|_{W^{2,q}(K_0)}&\le C(K_0,q)
 \quad(1<q<\infty)\label{ulocal}
\end{align}
for every compact subdomain $K_0$. The constants are independent
of $L,\delta$ and $w\in(0,1)$. At either end, with $u_\infty$
the corresponding end value,
\begin{equation}\label{uend}
 |u-u_\infty|\le C(r^{-p/2}+r^{-\tau})
\end{equation}
uniformly. For fixed parameters $u-u_\infty=O_2(r^{-p})$
sufficiently far out, with a possibly parameter-dependent
constant.
\end{lemma}
\begin{proof}
Put $F_\delta(z)=\int_w^z y\beta_\delta(y)\dd y$. It vanishes
below $w$, is convex, and is nonnegative everywhere. Minimize
\[
 \int_D\left(\tfrac12|\grad v|^2+
         \chi_L\frac RA F_\delta(v)\right)\dv_{g_0}
 \quad\text{in } u_0+\D .
\]
Truncation to $[w,1]$ preserves the class by the observation
after \eqref{sob}, does not increase the Dirichlet integral and
does not raise the potential. The energy of $u_0$ is at most
\[
 \tfrac12\int_D|\grad v_{\rm ref}|^2\dv_{g_0}
      +\frac1{2A}\int_D R\dv_{g_0}.
\]
The gradient norms of a truncated minimizing sequence are
bounded. Subtracting $u_0$, extract a weakly convergent
subsequence in $\D$, with local $L^2$ convergence and almost
everywhere convergence after further extraction. Fatou's
lemma for the potential and weak lower semicontinuity for the
Dirichlet term give a minimizer in the interval. Since it
minimizes in the unrestricted class, compactly supported
variations give \eqref{ueqn}. The difference of two weak
solutions tested against that difference gives uniqueness by
monotonicity of $z\beta_\delta(z)$. Density is applicable
since the potential has compact support and the right hand
side grows at most linearly in $u$.

The same comparison and \eqref{sob} give \eqref{uenergy}.
The right side is bounded by $R/A$, locally bounded even at the
seam. The coefficients are Lipschitz there, so \eqref{ulocal}
follows from Section~\ref{neutral}. In particular $u$ is
$C^{1,\alpha}$ on compact sets for all $\alpha<1$ and smooth
in the two open halves. On rescaled end annuli use \eqref{ann}
and $R=O(r^{-2-\tau})$ to obtain \eqref{uend}. Once the cutoff
vanishes the estimate of Lemma~\ref{flux} applies to
$u-u_\infty$.
\end{proof}

\subsection{The conformal contribution}
In the ordinary parts of the double,
\begin{equation}\label{vpositive}
 (-A\Delta_{g_0}+R)u=(1-\chi_L\beta_\delta(u))Ru\ge0 .
\end{equation}
The normal jump in \eqref{jumpsign} is zero. The new metric
$u^{4/p}g_0$ is complete and asymptotically flat on both ends
after constant rescaling on the negative end. Its scalar
curvature on either end is integrable since the new scalar
measure has density $(1-\chi_L\beta_\delta(u))u^2$ relative
to $R\dv_{g_0}$. Let $I=\Phi_g(u)$ at the positive end and
$s_u$ be the infimum of separator areas on the new double.
Proposition~\ref{seam} and Lemma~\ref{fold} give
\begin{equation}\label{geo}
 m-\frac{2I}{p\omega}
 \ \ge\ \frac12\left(\frac{s_u}{\omega}\right)^{p/N}
 \ \ge\ \frac{w^2a}{2}.
\end{equation}
The middle quantity will be retained for equality. We next
show that the flux removed on that end is at least the charge
contribution, up to vanishing errors.

\section{The signed flux identity}\label{square}

\subsection{Choosing the multipliers}
On the region where the switch is fully on, consider
\[
 X=h(u)\grad u-\frac p2 t(u) E_0.
\]
For $\chi_L=1$ the terms involving $\grad u$ and the field
norm in its divergence, after using $R\ge Np|E_0|^2$, are
\begin{equation}\label{quad}
 h'|\grad u|^2-\tfrac p2 t'\langle\grad u,E_0\rangle
                      +\tfrac{p^2}4 hu |E_0|^2 .
\end{equation}
The determinant vanishes precisely when $(t')^2=4h'hu$.
We want $t(k)=0$ at a lower level $k$ and $t(1)$ as large as
possible relative to $h(1)$. For $h(k)=0$ and $h'\ge0$,
Cauchy--Schwarz yields
\[
 t(1)\le\int_k^1\sqrt{2(h^2)'z}\dd z
 \le h(1)\sqrt{1-k^2}.
\]
Equality is obtained for $(h^2)'$ proportional to $z$. This
explains both the square root and the choice $1-w^2=c^2$.
At the lower level we regularize $h$ while preserving the
determinant identity.

Take any $k\in(w+\delta,w+2\delta)$, set $d=\sqrt{1-k^2}$,
choose $0<\eta<d^2$, and for $k\le z\le1$ put
\begin{equation}\label{ht}
 h(z)=\frac{\sqrt{z^2-k^2+\eta}}{d},\qquad
 t(z)=\frac{z^2-k^2}{d}.
\end{equation}
Then
\begin{equation}\label{htid}
 hh'=z/d^2,\qquad t'=2z/d,\qquad
 0\le t\le dhz\le chz,\qquad h\le\sqrt2 .
\end{equation}
Indeed $z^2-k^2\le (1-k^2)z^2$ is equivalent to
$k^2(1-z^2)\ge0$. Here $d<c$ and $z$ is positive. The
inequality involving $t$ pays for charge of either sign.

\begin{lemma}[Flux bound]\label{squares}
Use $g_0$ in all the following operations. On $u>k$ define
\begin{align}
 \Pcal={}&\frac{u}{d^2h}
       \left|\grad u-\frac{pdh}{2}E_0\right|^2 \notag\\
 &+\frac{hu}{A}\big(R-Np|E_0|^2-2Nc|\rho_0|\big)
       +\frac p2\big(chu|\rho_0|-t\rho_0\big),\label{defect}
\end{align}
with $h=h(u)$ and $t=t(u)$. Then $\Pcal\ge0$ and
\begin{equation}\label{fluxbound}
 h(1) I-\frac{pd\omega Q}{2}
 \ge \int_{\{u>k\}}\Pcal\dv_{g_0}
          -\frac{\sqrt2}{A}\int_D(1-\chi_L)R\dv_{g_0}.
\end{equation}
\end{lemma}
\begin{proof}
The first square in \eqref{defect} has cross term
$-pu\langle\grad u,E_0\rangle/d$ and field coefficient
$p^2hu/4=Nphu/A$. The coefficient $2N/A=p/2$ cancels the
two terms involving $c|\rho_0|$. Thus \eqref{ueqn} with
$\beta_\delta=1$ gives
\begin{equation}\label{divx}
 \divg X=\Pcal-(1-\chi_L)\frac{hu}{A}R.
\end{equation}
The last two terms in \eqref{defect} are nonnegative by
\eqref{doubleenergy} and \eqref{htid}. The normal components
of $X$ agree across the seam, since $u$ is $C^1$ and
\eqref{reflect} holds. Hence the divergence identity holds
weakly across the seam in the indicated open set.

We justify the inner boundary without a regular level
assumption on the trace. For $0<\xi<1-k$ let $\zeta_\xi(z)$
be zero through $k$, linear from zero to one on
$[k,k+\xi]$, and one thereafter. Use the vector field
$\zeta_\xi(u)X$, taken as zero below $k$. Its additional
divergence on the transition region is
\[
 \xi^{-1}h|\grad u|^2
     -\frac{p}{2\xi}t\langle\grad u,E_0\rangle .
\]
The first summand is nonnegative. The second is bounded in
absolute value by $(p/d)|\grad u|\,|E_0|$ there, since
$t(z)\le2(z-k)/d$. This is integrable by \eqref{uenergy} and
\eqref{doubleenergy}, and its integral over $k<u<k+\xi$
tends to zero. The product rule follows by Lipschitz truncation
on each side and cancellation of the normal traces. Equivalently
one can smooth the ramp and pass to its limit. Weak gradients
of $u$ vanish almost everywhere on each constant level.

At the negative end the truncated field vanishes far out.
At the positive end the ramp is one far out. We check the
limiting flux since no pointwise asymptotics of $E$ were
assumed. By coarea and square integrability, in each large
dyadic annulus one can choose a sphere of radius $r$ with
\[
 \int_{S_r}\big(|\grad u|^2+|E|^2\big)\da_g=o(r^{-1}).
\]
The integral of the sum of the norms on that sphere is
$o(r^{p/2})$ by Cauchy--Schwarz. For fixed parameters,
$u-1=O(r^{-p})$ there, hence the errors in replacing $h,t$
by $h(1),t(1)$ have vanishing integrated flux. The two
unweighted fluxes have limits by harmonicity and integrability
of the divergence. The flux of $X$ along these spheres tends
to $h(1)I-pd\omega Q/2$ since $t(1)=d$.

Integrate over the truncated double, first sending the outer
spheres to infinity and then $\xi$ to zero. All terms on the
right of \eqref{divx} are integrable for fixed parameters,
using $h\ge\sqrt\eta/d$ and \eqref{uenergy}. Keeping the
nonnegative sign of the first ramp term and using
$hu\le\sqrt2$ gives \eqref{fluxbound}.
\end{proof}

\subsection{Passage to the sharp support}
Combining \eqref{geo} and \eqref{fluxbound} gives
\begin{align}
 m\ge{}&\frac12\left(\frac{s_u}{\omega}\right)^{p/N}
       +\frac{d}{h(1)}Q
       +\frac{2}{p\omega h(1)}\int_{\{u>k\}}\Pcal\dv_{g_0}
       -e_L ,\label{master}\\
 e_L={}&\frac{2\sqrt2}{p\omega A}\int_D(1-\chi_L)R\dv_{g_0}.
 \notag
\end{align}
Here $h(1)\ge1$. As $L\to\infty$ the error tends to zero by
integrability. For fixed $c$, let $\delta,\eta\downarrow0$
with the stated restrictions on $k,d,\eta$. Then
$d\to c$, $h(1)\to1$. The first term in \eqref{master} is at
least $w^2a/2$, so \eqref{support} follows. Nothing requires
interchanging an end flux limit with the parameter limit.
Each flux in \eqref{master} has already been evaluated.

Negative slopes follow by replacing $E$ by $-E$. At $c=0$ use
Proposition~\ref{seam} with $v=1$, which works also if
$\lambda=0$. The slopes $\pm1$ follow by continuity from the
open interval when $\lambda=1$. Maximizing the strictly concave
quadratic in $c$ gives \eqref{law}, since the optimal slope is
the closest point of $[-\lambda,\lambda]$ to $Q/a$.
This proves the lower bound of Theorem~\ref{main}.

\subsection{A remainder on the fixed double}
Take a sequence of the preceding parameters with $L\to\infty$
and $\delta,\eta\to0$ at fixed $c\in(0,1)$.
By Lemma~\ref{uexist} there is a subsequence with
$u\to U$ locally in $C^1$ and weakly in $W^{2,q}$ on compact
subdomains for every finite $q>1$. This uses a diagonal choice
over integer exponents and an exhaustion. The limit satisfies
\begin{gather}
 w\le U\le1,\quad \grad U\in L^2,\quad U-u_0\in L^{2^*},
 \quad U\to 1,\ w \text{ on the ends},\label{Ureg}\\
 0\le\Delta_{g_0}U\le RU/A,\qquad
 \Delta_{g_0}U=RU/A\quad\text{on }\{U>w\}.\label{Uineq}
\end{gather}
The end limits are uniform by \eqref{uend}. For the equation
on the open set, every compact subset is eventually above the
switch and inside the region where $\chi_L=1$. The inequalities
follow by weak convergence and hold almost everywhere.
No regularity of the boundary of $\{U>w\}$ has been assumed.

Put on that open set
\[
 b_U=\sqrt{U^2-w^2},\quad h_*=\frac{b_U}{c},
 \quad t_*=\frac{b_U^2}{c}.
\]
Denote by $\Pcal_*$ the expression \eqref{defect} with
$u,h,t,d$ replaced by $U,h_*,t_*,c$. Fatou's lemma on
the two open halves of the double yields
\begin{equation}\label{limitdef}
 m-cQ-\frac{1-c^2}{2}a
 \ge\frac{2}{p\omega}\int_{\{U>w\}}\Pcal_*\dv_{g_0}.
\end{equation}
For example, if $w+\gamma\le U\le1-\gamma$,
with $\gamma>0$, the continuous function
\[
 c h_* U-t_*=b_U\left(U-\frac{b_U}{c}\right)
\]
has a strictly positive minimum on this range whenever it is
nonempty. Thus the integral of $|\rho_0|$ on this part is
bounded by the deficit times a constant depending only on
$n,c,\gamma$. This control need not persist near either
endpoint of the range.

\begin{cor}[Identities in equality]\label{active}
If the left side of \eqref{limitdef} is zero, then on the
active part of each open half,
\begin{equation}\label{activeeq}
 \grad U=\frac p2 b_U E_0,\qquad
 R=Np|E_0|^2,\qquad \rho_0=0 .
\end{equation}
Moreover $s_u\to w^{2N/p}|\Sigma|$ along the chosen sequence.
\end{cor}
\begin{proof}
The nonnegative terms in \eqref{defect} vanish individually
in their limiting form where $U>w$. By smoothness in either
active open half this holds pointwise there. The strict
coefficient just calculated gives $\rho_0=0$ wherever $U<1$.
At a maximum $U=1$ the strong maximum principle for
subharmonic functions forces local constancy within the active
half. The square and equation give $E_0=0$ and $R=0$ there.
The convergence of $s_u$ follows by retaining its term in
\eqref{master} and using \eqref{geo}.
\end{proof}

\section{The endpoint and capacity}\label{capacity}

At unit slope the area coefficient in \eqref{support} vanishes.
The double still has two distinct ends. Their positive capacity
provides a strict comparison for each fixed exterior, without
a uniform strict improvement over all data at fixed $a,Q$.

\subsection{A quantitative mass--charge gap}
Use the double of the minimal exterior as in Section~\ref{obstacle}.
Define
\begin{equation}\label{capdef}
 \Capa=\inf_v\int_D|\grad v|^2\dv_{g_0},\qquad
 \Bcal^2=\frac{p^2}{4}\int_D|E_0|^2\dv_{g_0}
        =\frac{p^2}{2}\int_M|E|^2\dv_g ,
\end{equation}
where $v$ runs over locally Lipschitz functions of finite
Dirichlet energy with uniform limits one and zero at the
positive and negative ends. This definition does not divide
energy by any sphere area. A smooth transition gives finiteness
of $\Capa$. To see strict positivity, if energies tend to zero,
the radial estimate preceding \eqref{ann}, applied to the
difference from the respective end constant, implies convergence
in $L^2$ to those constants on two fixed annuli. Poincar\'e on a
connected compact region containing both annuli would make the
difference of their averages tend to zero, a contradiction.

There is a one-ended interpretation. For functions with limits
one and zero, replacing $v$ by $(v+1-v\circ\iota)/2$ cannot
increase the energy. The new trace is $1/2$ and the energies
of its two restrictions are equal. Conversely any locally
Lipschitz function on $M$ with trace zero and end value one
gives such a symmetric transition by halving it, adding $1/2$
on the positive side and reflecting by one minus that value.
Thus $\Capa$ is half the one-sided energy capacity of the horizon.
This factor is needed even in Schwarzschild.

\begin{theorem}[Endpoint remainder]\label{gap}
Suppose \eqref{energy} holds with $\lambda=1$. Then
\begin{equation}\label{endpoint}
 m-|Q|\ge\frac{2}{p\omega}
 \sup_{s>0}s^2\left[\Capa\,\arcsinh^2(1/s)-\Bcal^2\right]_+
 \ >\ 0,
\end{equation}
where $[x]_+=\max(x,0)$.
\end{theorem}
\begin{proof}
Reverse $E$ if necessary to obtain $Q\ge0$. For $c_j\uparrow1$
let $U_j$ be limits as in \eqref{limitdef}. The estimates in
Lemma~\ref{uexist} pass to these functions and are independent
of $w_j=\sqrt{1-c_j^2}$. In particular the compact bounds on
second derivatives in $L^q$ use only a bound for the right
hand side of \eqref{ueqn}, with no derivative of the switch.
Pass to a subsequence with local $C^1$ limit $V$. It has
$0\le V\le1$, finite energy, and the two end values one and
zero by the uniform estimate \eqref{uend}. All applications of
the Penrose inequality have been to metrics with strictly
positive limiting factors on both ends.

Put $G=pE_0/2$. At each point of $\{V>0\}$ off the seam we
eventually have $U_j>w_j$, and the first square in
\eqref{limitdef} converges to $|\grad V-VG|^2$. Indeed its
coefficient is $U_j/(c_j\sqrt{U_j^2-w_j^2})\to1$.
On $\{V=0\}$ the desired density $|\grad V-VG|^2$ vanishes, since
$V$ is differentiable and nonnegative. Nonnegativity alone
gives the lower limit inequality there, without convergence
of the square coefficients. Extending each integrand by zero on its inactive region,
Fatou's lemma gives
\begin{equation}\label{endpoint2}
 m-Q\ge\frac2{p\omega}\int_D|\grad V-VG|^2\dv_{g_0}.
\end{equation}
For $s>0$ the function $\arcsinh(V/s)$ has end difference
$\arcsinh(1/s)$. Pointwise Cauchy--Schwarz, applied to
$s((\grad V-VG)/s)+VG$, yields
\[
 |\grad\arcsinh(V/s)|^2
 =\frac{|\grad V|^2}{s^2+V^2}
 \le\frac{|\grad V-VG|^2}{s^2}+|G|^2.
\]
The integral on the left is at least $\Capa\,\arcsinh^2(1/s)$.
Combining with \eqref{endpoint2} and taking the supremum proves
the estimate. A sufficiently small fixed $s$ gives strict
positivity because $\Capa>0$ and $\Bcal<\infty$.
\end{proof}

\subsection{Evaluating the capacity estimate}
The supremum can be written in terms of a single scalar parameter.
For $b=\Bcal/\sqrt{\Capa}$ put
\[
 \Psi(b)=\sup_{z>0}\frac{[z^2-b^2]_+}{\sinh^2 z}.
\]
Changing variables $z=\arcsinh(1/s)$ gives the lower bound
$(2\Capa/(p\omega))\Psi(b)$ in \eqref{endpoint}.

\begin{prop}\label{optgap}
One has $\Psi(0)=1$. For $b>0$ there is a unique $z_b>0$
satisfying
\[
 z_b^2-z_b\tanh z_b=b^2 .
\]
Then
\begin{equation}\label{gapshape}
 \Psi(b)=\frac{2z_b}{\sinh(2z_b)}.
\end{equation}
In particular $\Psi$ is continuous and strictly decreasing
on $[0,\infty)$ and $\Psi(b)\sim (4/e)b e^{-2b}$ as
$b\to\infty$.
\end{prop}
\begin{proof}
For $b=0$, use $\sinh z\ge z$ and take $z\downarrow0$.
For $b>0$ the quotient vanishes below $b$, is positive above
$b$ and tends to zero at infinity. On $z>b$ its derivative
has the sign of $b^2-(z^2-z\tanh z)$. The derivative of
$z^2-z\tanh z$ is
\[
 (z-\tanh z)+z\tanh^2 z>0.
\]
Its values run from zero to infinity. The unique critical point
is above $b$ and gives \eqref{gapshape} by substitution.
Continuity at zero and strict monotonicity follow from the
formula. Finally
$z_b-b=z_b\tanh z_b/(z_b+b)\to1/2$ since $z_b/b\to1$.
Inserting this in \eqref{gapshape} proves the asymptotic.
\end{proof}

\begin{cor}\label{collapse}
For any sequence satisfying the unit-cost hypothesis in fixed
dimension with $m_j-|Q_j|\to0$ and bounded $\Bcal_j$, one has
$\Capa_j\to0$. More generally if $\Capa_j$ is bounded below
by a positive constant and $m_j-|Q_j|\to0$, then
$\Bcal_j^2/\Capa_j\to\infty$.
\end{cor}
\begin{proof}
On a subsequence with $\Capa_j$ bounded below and
$\Bcal_j/\sqrt{\Capa_j}$ bounded above, the lower bound
following \eqref{endpoint2} is uniformly positive.
\end{proof}

For a normalization check take $E=0$ and the Schwarzschild
metric with area parameter $a$. The one-sided harmonic potential
with values zero and one is $S(r)=\sqrt{1-a/r^p}$.
Its outward flux is $p\omega a/2$. Its energy equals its flux
by integration by parts, and it minimizes energy by orthogonality
to zero-trace variations. For the stated class of competitors
the boundary term of the cross integral at infinity vanishes
because the difference tends uniformly to zero and the flux
density of $S$ has fixed sign and bounded integral. Hence
$\Capa=p\omega a/4$ and \eqref{endpoint} gives $m\ge a/2$,
with equality for this example.

\section{Equality at a positive interior slope}\label{trace}

For the next three sections assume the smooth boundary is
minimal and strictly outer minimizing, after restriction by
Lemma~\ref{largest}. Fix a supporting slope $0<c<1$, $c\le
\lambda$, and suppose
\begin{equation}\label{eqhyp}
 m=cQ+\frac{w^2a}{2},\qquad w=\sqrt{1-c^2}.
\end{equation}
We do not assume that $c=Q/a$. In particular the argument must
exclude equality on the open linear branch when $\lambda<1$.
The limiting potential $U$ of \eqref{Ureg} carries the relevant
information. We first identify its trace and mass at the
positive end.

\begin{lemma}\label{tracelemma}
$U=w$ and $dU=0$ along $\Sigma$.
\end{lemma}
\begin{proof}
If $U>w$ somewhere on the seam, both restrictions are at least
$w+2\gamma$ in a two-sided neighborhood of a smaller patch,
for some $\gamma>0$. Take a smooth nonnegative function
$\theta\le1$ on $M$ supported there in the sense that both
lifts of its support lie in this neighborhood. Choose it
strictly positive on a relatively open subset of the patch.
Local uniform convergence and $u\ge w$ give
$u\ge w+\gamma\theta$ on both copies for all sufficiently
late members of the sequence. Lemmas~\ref{fold} and
\ref{detect} give
\[
 s_u\ge I_g((w+\gamma\theta)^{2N/p})
          >w^{2N/p}|\Sigma|.
\]
The strict lower bound is independent of the member, contradicting
Corollary~\ref{active}. Thus the trace is $w$. Since $U$ is
$C^1$ across the double and has a minimum at every seam point,
its differential vanishes there.
\end{proof}

On the negative half, subharmonicity, trace $w$ and end value
$w$ imply $U=w$ throughout by exhaustion. This observation also
explains why one cannot expect \eqref{activeeq} to hold on the
entire double. From now on use $U$ on $M_+$ and write
\[
 V_0=R_g/A,\qquad L_g=-\Delta_g+V_0.
\]
We have $L_g U\ge0$. It vanishes on the active region and hence
off a compact set since $U\to1>w$. It is locally bounded by
$V_0 U$. On the contact set $\{U=w\}$ all first and second
weak derivatives of $U$ vanish almost everywhere there.
Indeed the usual level-set assertion for first weak derivatives
applies first to $U$ and then to each first derivative, which
vanishes on the contact set. Thus the possible slack is exactly
$wV_0$ there, up to null sets.

\begin{lemma}[Mass of the limiting metric]\label{endlim}
Under \eqref{eqhyp}, $U-1=O_2(r^{-p})$, $E=O_1(r^{-N})$ and
$V_0=O_1(r^{-2N})$ near infinity. The metric $\widehat g=U^{4/p}g$
has mass $w^2 a/2$ and is scalar flat outside a compact set.
\end{lemma}
\begin{proof}
On the end \eqref{activeeq} holds. If
$f=\arccosh(U/w)$ there, it gives
\[
 df=\frac p2 E^\flat,\qquad
 \Delta_g f=0,\qquad
 f\to\arccosh(1/w).
\]
The barrier proof in Lemma~\ref{flux} gives decay with two
derivatives of the difference from its limit. The asserted
estimates follow from $U=w\cosh f$, $df=(p/2)E^\flat$ and
$V_0=p^2|E|^2/4$ there. Smoothness on the end follows from the
active equation. The flux satisfies
\[
 \Phi_g(U)=\frac{pc}{2}\,\omega Q .
\]
In fact $b_U\to c$ uniformly on spheres and $\int_{S_r}|E|\da_g$
is now bounded. The mass formula gives $m-cQ=w^2a/2$.
Scalar flatness on the end follows from $L_gU=0$ there.
\end{proof}

It would be premature to apply smooth rigidity to $\widehat g$
at this point. The contact set might have positive measure in
the positive exterior, and $U$ is so far only $W^{2,q}$ across
its boundary. We show that its scalar slack vanishes by varying
the metric, without assuming regularity of that boundary.

\section{A variation that detects scalar curvature}\label{variation}

\subsection{Differentiating the least area}
We use a one-sided derivative of the area infimum, rather than
differentiating an assumed smooth family of minimizing surfaces.
For this purpose write $\alpha=2N/p$. Let $U$ be any positive
continuous function on $M$ with $U\ge w>0$ and trace $w$.
Let $Z\ge0$ be bounded, continuous and zero on $\Sigma$.
Assume on the end that $U-1,Z=O_1(r^{-p})$. For small $t\ge0$
put $U_t=U-tZ$.

\begin{lemma}\label{areaVar}
At a strictly outer minimizing boundary,
\begin{equation}\label{areaexp}
 I_g(U_t^\alpha)=w^\alpha|\Sigma|+o(t)
                \qquad(t\downarrow0).
\end{equation}
\end{lemma}
\begin{proof}
The trace gives the upper bound by using the original filling.
Choose $F_t$ within $t^2$ of the infimum. They may be taken in
one fixed compact truncation by \eqref{cut}, since the derivative
bounds imply strict mean convexity of coordinate spheres in
$U_t^{4/p}g$ uniformly for small $t$. The estimate
\[
 (w-t\|Z\|_\infty)^\alpha P_g(F_t)
 \le w^\alpha|\Sigma|+t^2
\]
and outer minimization give $P_g(F_t)\to|\Sigma|$. Every
sequence $t\downarrow0$ admits a subsequence along which
$\one_{F_t}$ converges in $L^1$. Its limit must give a
minimizing enclosure, hence equals $\one_{D_0}$ almost
everywhere by strictness.

We need convergence of measures as well. Along any such
subsequence take a weak measure limit $\mu$ of the perimeter
measures on the compact truncation, viewed inside a slightly
larger open manifold. Lower semicontinuity of variation against
nonnegative continuous test functions gives
$\mu\ge |D\one_{D_0}|_g$. Equality of total masses forces
equality of measures. This argument counts perimeter on
$\Sigma$ because we extended across the filling before taking
limits. Consequently
\[
 \int Z\dd |D\one_{F_t}|_g\longrightarrow
 \int_\Sigma Z\da_g=0.
\]
All subsequential limits agree. The mean value theorem gives
$U_t^\alpha\ge w^\alpha-CtZ$ with $C$ uniform, so
\[
 I_g(U_t^\alpha)+t^2\ge
 w^\alpha|\Sigma|-Ct\int Z\dd |D\one_{F_t}|_g .
\]
This gives \eqref{areaexp}.
\end{proof}

If another minimizer is present, $Z$ can have a positive trace
on it even though $Z$ vanishes on $\Sigma$. This is the reason
for choosing the largest least enclosure before applying the
lemma. The derivative concerns all near-minimizers, including
ones that are neither stationary nor smooth.

\subsection{A Dirichlet variation with a signed flux}
Here is the analytic fact used to change mass. Let $V\ge0$ be
smooth with $V=O_1(r^{-2N})$ and set $L=-\Delta_g+V$. Let $F$
be nonnegative, bounded, compactly supported in the interior
and nonzero in $L^1$.

\begin{lemma}\label{dirichlet}
The problem
\begin{equation}\label{Zeq}
 LZ=F,\qquad Z|_\Sigma=0,\qquad Z\to0
\end{equation}
has a solution $Z\in\D_0$ which is locally $W^{2,q}$ up to
the boundary for every finite $q>1$. It is positive inside,
has positive derivative into the exterior at $\Sigma$, is
$O_2(r^{-p})$ at infinity and satisfies
\begin{equation}\label{Zflux}
 -\Phi_g(Z)=\int_M\varphi F\dv_g>0,
 \qquad L\varphi=0,\quad \varphi|_\Sigma=0,\quad\varphi\to1.
\end{equation}
\end{lemma}
\begin{proof}
The form $\int(\langle\grad v,\grad z\rangle+Vvz)$ is bounded
and coercive on $\D_0$ by $V\in L^{n/2}$ and \eqref{sob}.
The forcing defines a continuous functional by H\"older.
This gives a unique energy solution. For $\varphi$ begin with
a smooth cutoff zero near $\Sigma$ and one near infinity.
The error under $L$ belongs to $L^{2n/(n+2)}$ by the decay
of $V$. Solve away the error in $\D_0$. Local estimates for the
linear equations give the asserted regularity, including the
boundary estimates where the forcing vanishes. The limits at
infinity follow from \eqref{ann} applied with the potential
on the left, using $\varphi-1$ on the end for the second
equation. By the maximum principle $Z>0$ and $0<\varphi<1$
in the interior. The boundary point lemma gives the indicated
positive derivative of $Z$.

On the end the barrier of Lemma~\ref{flux} is also a positive
supersolution for $L$. Comparison with a multiple of it gives
$Z=O(r^{-p})$. Since $V=O_1(r^{-2N})$, rescaled interior
estimates give the derivative bounds through order two and
$\grad\varphi=o(r^{-1})$. The flux of $Z$ converges by
integrability of $VZ$ outside the support of $F$. Green's
identity on the truncated manifold gives
\[
 \int_M\varphi F\dv_g
 =\lim_{r\to\infty}\int_{S_r}
 (Z\partial_\nu\varphi-\varphi\partial_\nu Z)\da_g.
\]
There is no inner boundary term. The first integral on the
right is $o(r^{N-p-1})=o(1)$ and $\varphi$ can be replaced by
one in the second by the derivative bound on $Z$. This proves
\eqref{Zflux}.
\end{proof}

\subsection{Excluding the contact slack}
\begin{prop}\label{noslack}
Under \eqref{eqhyp}, $L_gU=0$ on the original exterior,
including in the weak sense across the boundary of its contact
set. The function $U$ is smooth up to $\Sigma$.
\end{prop}
\begin{proof}
If the nonnegative bounded function $L_gU$ is nonzero on a set
of positive volume, choose a compact subset of the interior on
which it has positive integral. Multiply by the characteristic
function of this subset to obtain $0\le F\le L_g U$ as in
Lemma~\ref{dirichlet}. By Lemma~\ref{endlim} we may take
$V=V_0$. For the resulting $Z$ and $0<t<1$ sufficiently small,
\[
 U_t=U-tZ>0,\quad U_t|_\Sigma=w,\quad
 L_g U_t=L_g U-tF\ge0 .
\]
By Lemma~\ref{tracelemma} its derivative into the exterior is
$-t\partial_\nu Z<0$. On the even double the signed jump of
the derivative is twice this number. This is the favorable
sign in \eqref{jumpsign}. Interior nonsmoothness of $F$ is
allowed in Proposition~\ref{seam}, and $L_gU_t=0$ near
infinity. Lemma~\ref{flux} gives
\begin{equation}\label{massdecrease}
 m(U_t^{4/p}g)=\frac{w^2a}{2}
                     +\frac{2t}{p\omega}\Phi_g(Z).
\end{equation}
The coefficient of $t$ is strictly negative. On the other
hand, \eqref{evenineq} and Lemma~\ref{areaVar} give
\[
 m(U_t^{4/p}g)\ge
 \frac12\left(\frac{w^{2N/p}|\Sigma|+o(t)}{\omega}\right)^{p/N}
 =\frac{w^2a}{2}+o(t).
\]
Subtracting the constant, dividing by $t$ and taking the limit
contradicts \eqref{massdecrease}. Thus the slack vanishes
almost everywhere. Local and boundary elliptic regularity with
the smooth constant Dirichlet value give smoothness.
\end{proof}

\subsection{The zero slope}
There is a small decay issue at $c=0$. We have no active field
identity giving the stronger end decay of Lemma~\ref{endlim}.
The variation can use the ordinary Laplace equation instead.

\begin{prop}\label{zero}
If $R\ge0$, \eqref{af} holds and the minimal boundary is
strictly outer minimizing, then $m=a/2$ implies $R=0$.
\end{prop}
\begin{proof}
Otherwise take a nonzero nonnegative smooth compactly supported
$F\le R/(2A)$ in the interior and solve \eqref{Zeq} with
$V=0$. Put $U=1$ and $U_t=1-tZ$. For small $t>0$ we have
$U_t\ge1/2$ and
\[
 (-\Delta_g+R/A)U_t=-tF+(R/A)U_t\ge0 .
\]
As before the even derivative jump is negative and the area
variation is $o(t)$. On the end $U_t$ is harmonic, so the new
scalar measure is $U_t^2R\dv_g$ and remains integrable.
Proposition~\ref{seam}, which used Proposition~\ref{two} at
precisely this decay, gives the same contradiction to the
negative mass derivative in \eqref{Zflux}.
\end{proof}

This argument makes the later invocation of uncharged equality
independent of approximation at infinity. Equality has forced a
smooth scalar-flat metric. We never infer exact rigidity of a
limit solely from masses of smooth approximants.

\section{Reconstructing the equality metric}\label{rigid}

\subsection{The uncharged input for equality}
We specify the rigidity theorem being used since the original
higher-dimensional statement in \cite[Theorem 1.3]{BL} has a
spin qualification. The theorem of Lu and Miao
\cite[Theorem 1.1 and Remark 1.1]{LM} supplies the smooth
consequence we need without that qualification. For an
alternative treatment of the spin issue see
\cite[Section 7 and Remark 42]{EK}.

\begin{lemma}[Smooth consequence of Lu--Miao]\label{schw}
Let a smooth asymptotically flat scalar-flat one-ended
manifold of dimension $3\le n\le7$ have compact strictly
outer minimizing minimal boundary of area $B$. Under
\eqref{af}, if $m=\frac12(B/\omega)^{p/N}$, it is isometric
to spatial Schwarzschild outside and including the horizon.
\end{lemma}
\begin{proof}
Cut off a compact region along a sufficiently large coordinate
sphere $S$. The inner boundary is strictly outer minimizing in
that compact region, since all its enclosing competitors there
are competitors in the whole manifold. The boundary $S$ of
the asymptotically flat remainder is outer minimizing in the
remainder. Integrate the divergence of the outward normal of
the foliation by coordinate spheres from $S$ to any enclosure,
as in \eqref{cut}. The two induced metrics agree. Mean
curvatures computed with the outward normal of the compact
region at $S$ and with the normal into the end are equal.
These are the two normals compared in \cite[Theorem 1.1]{LM}.
Both pieces have nonnegative scalar curvature and the end
satisfies the stronger scalar decay automatically. The mass and
area are exactly the ones in their equality hypothesis.
Their rigidity conclusion identifies the glued metric in normal
coordinates with the Schwarzschild exterior. Here the original
metric is already smooth across the cut.
\end{proof}

\subsection{From the charged potential to a harmonic function}
Return to the positive slope case. By Proposition~\ref{noslack}
the metric $\widehat g=U^{4/p}g$ is smooth and scalar flat.
The conformal transformation law with the normal pointing
into the exterior is
\[
 H_{\widehat g}=U^{-2/p}
     \left(H_g+\frac{2N}{p}\partial_\nu\log U\right).
\]
Lemma~\ref{tracelemma} gives minimal boundary. Moreover $U\ge w$
and $U=w$ on $\Sigma$, so for any distinct enclosure $F$
\[
 P_{\widehat g}(F)\ge w^{2N/p}P_g(F)
      >w^{2N/p}|\Sigma|=|\Sigma|_{\widehat g}.
\]
Thus the area parameter of $\widehat g$ is $w^2a$, and its
mass is $w^2a/2$ by Lemma~\ref{endlim}. Lemma~\ref{schw}
identifies $\widehat g$.

We still have to determine $U$. A Schwarzschild metric alone
does not specify which conformal factor produced it. Define
\[
 f=\arccosh(U/w)
\]
on the whole positive half. This continuous function is
locally Lipschitz up to $\Sigma$. Indeed in $\{U>w\}$ its
differential has norm $(p/2)|E|$ by \eqref{activeeq}. In a
small convex coordinate half-ball this gives a uniform bound
on the directional derivatives along line segments on the
open intervals where $f>0$. At all intervening points $f=0$.
Integrating on intervals, including by limits at their
endpoints, proves the Lipschitz bound along the whole segment.

On $\{U=w\}$ we have $R=0$ almost everywhere because the
Laplacian vanishes there almost everywhere and
$L_gU=0$ with $U=w>0$. Thus $E=0$ almost everywhere there
by \eqref{energy}. The derivatives of the components of $E$
also vanish almost everywhere on that set by the level-set
property. Using the same property for $f$ gives
\begin{equation}\label{harmonicf}
 df=\frac p2 E^\flat\quad\text{a.e.},\qquad
 \Delta_g f=0\quad\text{weakly in the interior}.
\end{equation}
In the second assertion we used that the smooth divergence
vanishes almost everywhere on both parts. Thus there is no
surface divergence at the boundary of the active set. Interior
regularity makes $f$ smooth there as well. In fact the positive
end value and strong minimum principle give $f>0$ in the
interior.

Since $U=w\cosh f$, the change of Laplacian yields
\begin{equation}\label{tanh}
 \Delta_{\widehat g}\tanh f
 =U^{-2n/p}\divg_g(U^2\grad_g\tanh f)
 =w^2 U^{-2n/p}\Delta_g f=0 .
\end{equation}
The function $\tanh f$ has zero boundary value and limit $c$
at infinity. These values determine it uniquely by applying the
maximum principle on large compact truncations.

\subsection{Solving in Schwarzschild coordinates}
Let $s$ denote the area radius of $\widehat g$. Its expression
and a distinguished harmonic function are
\[
 \widehat g=S^{-2}\dd s^2+s^2g_{\Sph^N},\qquad
 S=\sqrt{1-w^2a/s^p}.
\]
Indeed the radial Laplacian on a function $\phi$ is
$Ss^{-N}(s^NS\phi')'$, and $s^NSS'=pw^2a/2$. The trace and
limit of $S$ are zero and one. By \eqref{tanh}, $\tanh f=cS$.
Consequently
\begin{equation}\label{rchange}
 U^2=\frac{w^2}{1-c^2S^2},\qquad
 r=s U^{-2/p},\qquad r^p=s^p+c^2a .
\end{equation}
The last identity follows by expanding $1-c^2S^2$ and using
$1-c^2=w^2$. In particular $s^p=w^2a$ gives $r^p=a$.

For the radial coefficient,
$ds/dr=(r/s)^{p-1}$ and $U^{-4/p}=(r/s)^2$. Hence
\begin{align*}
 U^{-4/p}S^{-2}(ds/dr)^2
 &=\frac{r^{2p}}{s^p(s^p-w^2a)}
   =\frac1{(1-c^2a/r^p)(1-a/r^p)} .
\end{align*}
To identify the charge, the radial unit normal for $g$ is
$\nu=U^{2/p}S\partial_s$. From \eqref{harmonicf} we obtain
\begin{align*}
 \langle E,\nu\rangle_g
 &=\frac2p\,U^{2/p} S\frac{c S'}{1-c^2S^2}\\
 &=\frac{ca\,U^{2+2/p}}{s^N}
   =\frac{ca}{r^N}.
\end{align*}
There is no tangential component. Thus $Q=ca$ and the metric
and field are \eqref{RN}. All formulae extend to the horizon
using the square root of $r-a^{1/p}$, since the zero of the
radial inverse coefficient there is simple.

\subsection{All scalar cases}
At a negative supporting slope reverse the field. At zero
slope, Proposition~\ref{zero} gives $R=0$, so \eqref{energy}
forces the whole field to vanish. Lemma~\ref{schw} applies
directly. Theorem~\ref{gap} excludes the two unit slopes.
For equality at the optimum, take its unique maximizing slope.
An interior nonzero supporting slope, including a nonzero
endpoint of $[-\lambda,\lambda]$ of modulus less than one,
forces $Q=ca$ as just shown. This proves necessity in
Theorem~\ref{attain}. The converse follows by the constant-flux
calculation in Section~\ref{shell}. For a general original
boundary all these arguments take place in the exterior of
$D_*$, which has the same mass, area parameter and asymptotic
charge.

\section{Sharpness and several fields}\label{shell}

\subsection{Projection of the constraint}
We first prove the vector lower bound. For $b\in K$ nonzero,
write $c=|b|$, $e=b/c$ and
\[
 E_e=\sum_i e_iE_i,\qquad Q_e=e\cdot Q,\qquad
 \rho_e=e\cdot\rho .
\]
The norm bound $|E_e|^2\le\sum_i |E_i|^2$ holds pointwise,
while $c|\rho_e|\le\sigma_K(\rho)$ uses $b,-b\in K$. Apply
\eqref{support} with $\lambda=c$. For $b=0$ use the uncharged
bound. This gives all the inequalities
\[
 m\ge \frac{1-|b|^2}{2}\,a+b\cdot Q,\qquad b\in K .
\]
Their maximum is \eqref{veck}, by completing the square.
In particular only the Euclidean projection $b_*$ of $Q/a$
onto $K$ is needed in equality.

The same formula admits a useful minimization representation.
For any $B\in\R^l$ and $b\in K$,
\begin{align}
 &\frac{|B|^2}{2a}+\sigma_K(Q-B)
         -\left(b\cdot Q-\frac a2|b|^2\right)\notag\\
 &\qquad=\frac{|B-ab|^2}{2a}
        +\sigma_K(Q-B)-b\cdot(Q-B)\ \ge0 .\label{duality}
\end{align}
The projection condition is
\[
 (Q-ab_*)\cdot(b-b_*)\le0\qquad(b\in K),
\]
obtained by differentiating the squared distance on each
segment from $b_*$ into $K$. At $B=ab_*$ both defects in
\eqref{duality} vanish. Thus
\begin{equation}\label{infimal}
 \F_K(a,Q)=\min_B
 \left(\frac a2+\frac{|B|^2}{2a}+\sigma_K(Q-B)\right).
\end{equation}
This is the quadratic regularization of a support function
in the sense of convex analysis \cite{Moreau,Rockafellar}.
The direct identity also shows that the optimal split is
unique, including for lower-dimensional $K$. It remains to
justify that the cost can actually be approached by smooth
exteriors. In particular, $|ab_*|=a$ is possible, while a
subextreme horizon is needed in the construction.

\subsection{The radial constraint and its boundary}
For $a>0$ put $r_0=a^{1/p}$. Consider a vector flux function
$q(r)$ and a mass function $H(r)$ for $r\ge r_0$. Here $H$ denotes a radial mass function. Define
\begin{equation}\label{radial}
 \begin{split}
 F(r)&=1-\frac{2H(r)}{r^p},\qquad
 g=F^{-1}\dd r^2+r^2g_{\Sph^N},\\
 E_i&=\frac{q_i(r)}{r^N}\sqrt{F}\,\partial_r .
 \end{split}
\end{equation}
On the open part with $F>0$, use radial distance $t$, for
which $\dot r=\sqrt F$ and $\ddot r=F'/2$. The warped product
formulas give
\begin{align}
 R_g&=\frac{Np}{r^2}(1-\dot r^2)-\frac{2N}{r}\ddot r
       =\frac{2N}{r^N}H',\label{radR}\\
 \rho_i&=r^{-N}\partial_t q_i
       =\frac{\sqrt F}{r^N} q_i',\qquad
 \sum_i|E_i|^2=\frac{|q|^2}{r^{2N}} .\label{radrho}
\end{align}
The area form on each sphere is $r^N$ times the unit sphere
area form, so the normalized flux there is exactly $q_i(r)$.
The divergence contains one factor $\sqrt F$. Losing that
factor would give a different radial differential inequality.
Specifically \eqref{vecenergy} is equivalent here to
\begin{equation}\label{radineq}
 H'\ge\frac{p|q|^2}{2r^{p+1}}+\sqrt F\,\sigma_K(q').
\end{equation}

Suppose $q=B$ near the horizon, $|B|<a$, $H(r_0)=a/2$ and
\eqref{radineq} is saturated near $r_0$. Then
\begin{equation}\label{initial}
 H(r)=\frac a2+\frac{|B|^2}{2a}-\frac{|B|^2}{2r^p},\quad
 F=(1-a/r^p)\left(1-\frac{|B|^2}{ar^p}\right).
\end{equation}
In particular $F'(r_0)=p(1-|B|^2/a^2)/r_0>0$. The change
$x=\sqrt{r-r_0}$ gives radial coefficient
$4x^2/F(r_0+x^2)$ with a positive smooth even extension to
$x=0$. The spherical coefficient is even as well. The field
is a smooth multiple of the unit radial vector on the half
collar, so the boundary is smooth and minimal.

If $F>0$ for $r>r_0$, radial projection to $r_0$ is
area nonincreasing, strictly contracting $N$-dimensional area
away from the boundary. More precisely the pulled-back horizon
volume form has comass $(r_0/r)^N$ and its integral on any
enclosure equals the horizon area by Stokes' theorem, also for
finite-perimeter enclosures by the divergence theorem. A tie
can have no perimeter in the open exterior, proving strict
outer minimization. There is no closed minimal hypersurface
in that open region. At a maximum of $r$ on one, the trace
of $\nabla^2 r$ on its tangent space is $NF/r>0$, contradicting
the intrinsic maximum principle. This argument also excludes
a closed minimal hypersurface extending from the interior to
any point of the open exterior.

For large $r$ in our constructions $q=Q$ and
$H=m_0-|Q|^2/(2r^p)$. In Cartesian coordinates
$g_{ij}=\delta_{ij}+(F^{-1}-1)x_ix_j/r^2$. Writing
$v=F^{-1}-1$ for the coefficient, radial differentiation
in the ADM integrand cancels the derivatives of $v$ and
leaves $Nv/r$. Consequently
\begin{equation}\label{massrad}
 m=\lim_{r\to\infty}\tfrac12 r^p (F^{-1}-1)
   =\lim_{r\to\infty}H(r)=m_0 .
\end{equation}
We have $g-\gflat=O_2(r^{-p})$ and the scalar tail
$Np|Q|^2 r^{-2N}$ is integrable. The distance to infinity is
infinite.

\subsection{Sending a source to infinity}
Fix $B$ as above. Take a smooth nondecreasing $\chi_L$ equal
to zero on $r\le L$ and one on $r\ge2L$, for $L>r_0$. Define
\begin{align}
 q(r)&=B+\chi_L(r)(Q-B),\label{shellq}\\
 H(r)&=\frac a2+\chi_L(r)\sigma_K(Q-B)
       +\int_{r_0}^r\frac{p|q(y)|^2}{2y^{p+1}}\dd y.
       \label{shellH}
\end{align}
The support function is evaluated on a fixed vector, so even
a nonsmooth convex cost gives smooth coefficients. Put
$P=\max(|B|,|Q|)$. Uniformly in $L$,
\[
 \frac a2\le H\le C_B=\frac a2+\sigma_K(Q-B)+\frac{P^2}{2a}.
\]
Choose $L^p>2C_B$. Equation \eqref{initial} applies before
the step, and $F>0$ on and after it. Also $F\le1$, so
$\chi_L'\sigma_K(Q-B)=\sigma_K(q')$ gives \eqref{radineq}.
All sources are compactly supported. By \eqref{massrad},
\begin{equation}\label{shellerror}
 \left|m-\left(\frac a2+\frac{|B|^2}{2a}
                       +\sigma_K(Q-B)\right)\right|
 \le \frac{P^2}{2L^p}.
\end{equation}
Indeed the difference of the energy integrals is supported on
$[L,\infty)$ and the squared norms both lie between zero and
$P^2$.

Taking $B=ab_*$ when $|b_*|<1$ and otherwise taking
$B\to ab_*$ through the open ball gives the infimum
\eqref{infimal}. This last limit is taken through regular
horizons. At $|B|=a$ the initial expression would have a
double zero and the radial distance to $r_0$ would be infinite.
The approximating argument does not regard this limit as a
compact boundary.

If a prescribed mass $m_1$ strictly exceeds the infimum, take
a constructed exterior of mass $m_0<m_1$. Farther out where
$r^p>2m_1$ and the flux is already constant, add
$(m_1-m_0)\widetilde\chi(r)$ to $H$ with another smooth
nondecreasing step. Since $H$ is nondecreasing and bounded
by $m_0$ beforehand, the new $F$ stays positive there.
The extra derivative in \eqref{radineq} is nonnegative, and
\eqref{massrad} gives exactly $m_1$. The charge and all horizon
properties are unchanged.

\begin{prop}[Saturating the pointwise constraint]\label{saturate}
The same infimum can be approached with \eqref{vecenergy}
an equality at every point and with compactly supported smooth
divergences.
\end{prop}
\begin{proof}
Keep $q$ from \eqref{shellq}. Start with \eqref{initial} and
on $r\ge L$ solve
\[
 H'=\frac{p|q|^2}{2r^{p+1}}+
 \sqrt{1-2H/r^p}\,\chi_L'\sigma_K(Q-B).
\]
As long as $F>0$ we have $a/2\le H\le C_B$. Taking
$L^p>4C_B$ gives $F\ge1/2$ on the interval of continuation.
Ordinary differential equation existence and continuation
therefore give a smooth solution throughout. Flatness of the
step at its endpoints gives smooth matching. Compared with
\eqref{shellH} the reduction in final mass is at most
\[
 \sup_{r\ge L}(1-\sqrt F)\,\sigma_K(Q-B)
 \le \frac{2C_B}{L^p}\sigma_K(Q-B).
\]
This tends to zero. Equation \eqref{radineq} is now an equality
and the same limiting argument applies.
\end{proof}

\subsection{When is the infimum attained?}
If $Q/a\in K$ and $|Q|<a$, choose constant flux $B=Q$.
The entire model \eqref{initial} has mass
$a/2+|Q|^2/(2a)$, the maximum in \eqref{veck} being obtained
at $Q/a$. This proves the promised scalar converse too.

Conversely suppose equality holds. If $|b_*|=1$, projecting
the field onto $b_*$ gives a unit-cost inequality and the mass
would be $b_*\cdot Q$. The strict estimate of Theorem~\ref{gap}
rules this out. If $b_*=0$ the mass is $a/2$ and
Proposition~\ref{zero} gives scalar flatness on the largest
minimizer's exterior. Equation \eqref{vecenergy} gives zero
fields there, in particular $Q=0$, and Lemma~\ref{schw}
identifies the metric.

In the remaining case put $c=|b_*|$ and $e=b_*/c$.
We have equality for the projected field at slope $c$. The
scalar classification gives $Q_e=ca$ and the metric
\eqref{RN} with $Q_e$ in place of $Q$. In this exterior
$R=Np|E_e|^2$ pointwise. The identity
\[
 \sum_i|E_i-e_iE_e|^2=\sum_i |E_i|^2-|E_e|^2
\]
and nonnegativity of the source cost force every orthogonal
component to vanish. Thus $Q=eQ_e=ab_*$ and the vector field
has the stated radial form. This finishes Theorems~\ref{main},
\ref{attain} and \ref{multi}.

\subsection{Two different geometries of the cost}
For $K$ the Euclidean ball of radius $\lambda$ the classification
depends only on $|Q|$. It includes the electric and magnetic
two-field case with simultaneous cost
$\lambda\sqrt{\rho_1^2+\rho_2^2}$. In particular when $n=3$
and $\lambda=1$, no cancellation of the divergence of one
field against that of the other is needed in the hypothesis.

For $K=\prod_i[-\lambda_i,\lambda_i]$ with
$\sum_i\lambda_i^2\le1$, the cost is
$\sum_i\lambda_i|\rho_i|$ and the bound separates into
\[
 \F_K(a,Q)=\frac a2+\sum_i
 \begin{cases}
  Q_i^2/(2a),& |Q_i|\le a\lambda_i,\\
  \lambda_i|Q_i|-a\lambda_i^2/2,& |Q_i|\ge a\lambda_i .
 \end{cases}
\]
Different coordinates can enter their linear regimes at
different times. A coordinate with $\lambda_i=0$ has no
effect on this lower envelope, even though its field still
contributes to scalar curvature. In fact a nonzero charge in
such a coordinate guarantees nonattainment. The distinction is
realized by placing that flux arbitrarily far from the horizon.

\section{Testing the quadratic formula}\label{counter}

\subsection{A connected horizon with a compact source}
Take $n=3$, $\lambda=1$, $Q>a>0$. The unrestricted quadratic
bound would require $m\ge a/2+Q^2/(2a)$. Equations
\eqref{infimal} and \eqref{diff} already give examples below
this value. More explicitly, for a positive inner flux $B<a$,
\[
 \frac a2+\frac{B^2}{2a}+Q-B
       =Q+\frac{(a-B)^2}{2a}.
\]
Choose $B$ with $a-B<Q-a$, then take $L$ large in
\eqref{shellerror}. The resulting smooth exterior has a
connected outermost minimal sphere, a nonnegative compactly
supported source, and both the enhanced condition and the
strict inequality
\begin{equation}\label{failure}
 Q<m<\frac a2+\frac{Q^2}{2a}.
\end{equation}
Proposition~\ref{saturate} even permits pointwise saturation
of the curvature condition. The strict lower inequality follows
from Theorem~\ref{gap}. The horizon itself carries flux $B$,
for which the original quadratic expression is smaller.
The construction therefore does not contradict an inequality
using horizon charge of the same sign as the added charge.

\subsection{An explicit choice and a smooth filling}
We give a second construction with zero inner field so that
the minimal sphere can lie in the interior of a smooth complete
one-ended manifold. This removes any dependence of the example
on whether an inner boundary is permitted. Let $Q=3a$, $B=0$,
$L=32a$ and take any smooth nondecreasing step as above.
Then $C_B=8a$, so $L>2C_B$ and
\[
 \frac{7a}{2}\le m\le\frac{7a}{2}+\frac{9a}{64}<5a
    =\frac a2+\frac{Q^2}{2a}.
\]
Near $r=a$ this is the Schwarzschild metric of mass $a/2$
with zero field. Continue across the throat by reflection in
distance. On the new side let $r$ initially increase away
from the throat, and choose $R_0>8a$. We shall join a round
three-sphere of radius $R_0$ before its equator.

Let $\theta$ be a smooth nondecreasing step rising on
$[R_0/2,3R_0/4]$. On the new side use
\begin{equation}\label{cap}
 H_{\rm in}(r)=(1-\theta(r))\,a/2+
            \theta(r)\frac{r^3}{2R_0^2},
 \qquad a\le r<R_0.
\end{equation}
On the transition interval $r^3/R_0^2\ge R_0/8>a$, so
$H_{\rm in}'\ge0$. Both $a/r$ and $r^2/R_0^2$ are strictly
below one for $a<r<R_0$. Their convex combination therefore
makes $F_{\rm in}=1-2H_{\rm in}/r$ positive there. Near
$r=R_0$ the metric is exactly
\[
 (1-r^2/R_0^2)^{-1}\dd r^2+r^2g_{\Sph^2}.
\]
Writing $r=R_0\sin(t/R_0)$ continues it smoothly through the
equator and to the opposite pole. Equation \eqref{radR} gives
nonnegative scalar curvature throughout the added part,
including the equator and pole by smoothness. Put $E=0$ on it.

The throat is smooth because both collars are exactly
Schwarzschild there. In distance the radius has a smooth even
extension, also seen by solving
$\ddot r=a/(2r^2)$ with $r=a$ and $\dot r=0$ at the throat.
The added cap is compact, and the original end is unchanged.
No compact minimal surface can enter the open region beyond
the throat toward infinity by the maximum argument after
\eqref{initial}. Contact from inside with the throat forces
local coincidence by the minimal surface maximum principle.
The throat is consequently an outermost minimal surface,
although the cap may contain other minimal surfaces farther
inside.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex]
 \fill[rust!13] (2,-1.5) rectangle (3.4,1.5);
 \draw[very thick,ink] (-5,0) .. controls (-5,1.9) and (-3.4,2.05)
 .. (-2,1.1) .. controls (-.95,.38) and (-.55,.32) .. (0,.35)
 .. controls (1,.4) and (2.9,1.25) .. (5.2,1.7);
 \draw[very thick,ink] (-5,0) .. controls (-5,-1.9) and (-3.4,-2.05)
 .. (-2,-1.1) .. controls (-.95,-.38) and (-.55,-.32) .. (0,-.35)
 .. controls (1,-.4) and (2.9,-1.25) .. (5.2,-1.7);
 \draw[sea,very thick] (-.26,-.34)--(-.26,.34);
 \node[sea,above] at (-.26,.47) {throat};
 \node[ink] at (-3.55,0) {cap};
 \node[rust,above] at (2.7,1.5) {source};
 \draw[->,sea,thick] (3.6,0)--(5.3,0) node[right] {$Q$};
 \node[below] at (.55,-1.03) {$E=0$};
\end{tikzpicture}
\caption{The filled example, shown schematically in radial
distance. The round cap is behind the outermost minimal sphere.
Charge is produced in a compact shell in the opposite direction.}
\end{figure}

\subsection{Comparison with the published formula}
In the notation of \cite[Section 2]{CM}, we use the powers of $r$
in the asymptotic definition with exponent $-1$. To make the
convention explicit, the arXiv text of \cite[p.~7]{CM} prints
the interval for that exponent as $(-1/2,-1]$, which read
literally is empty. We interpret the endpoints in their usual
order $[-1,-1/2)$. Our comparison concerns this nonempty
interpretation. Indeed the smooth filled example has one asymptotically flat end, $g-\gflat=O_2(r^{-1})$
and $E=O_1(r^{-2})$. Both $R$ and $\divg E$ are integrable,
the latter supported in the step annulus, and
$R\ge2|E|^2+4|\divg E|$ throughout. The exterior sphere has
area $4\pi a^2$, and the charge $Q_\infty$ of their flux
definition is $3a$. Substitution into the right side of
\cite[Theorem 2.1, (2.5)]{CM} gives
\[
 \left(\frac{4\pi a^2}{16\pi}\right)^{1/2}
 \left(1+\frac{4\pi(3a)^2}{4\pi a^2}\right)=5a.
\]
This exceeds the mass just bounded above. Thus that displayed
quadratic conclusion, with the indicated total charge and
without a charge--area restriction, fails even in the smooth
case. The decay used here is the usual inverse first power for
the metric and inverse second power for the field. The example
requires no interpretation of a weak interface or a
distributional shell.

The upper bound \eqref{upper} is consistent with this example.
A sufficient extra condition for the quadratic conclusion is
$4\pi Q_\infty^2\le|\Sigma|$ when the horizon is outer
minimizing, by Theorem~\ref{main}. If the field is
divergence-free and the horizon a connected stable sphere,
this condition is automatic by the earlier stability estimate.
Replacing it by compact support of the divergence is exactly
the step that the shell tests.

\section{Charged interfaces}\label{corner}

The argument gives a transmission theorem in which the
singular part of scalar curvature pays for a jump of the
normal flux. This also describes a distinction between two
uses of a double. For smooth rigidity we pass to a strictly
outer minimizing exterior and solve the equation in a fixed
metric. For the inequality with corners one can approximate
the entire doubled data first. The comparison is then between
ends and there is no need to follow a minimizing hypersurface
through a charged interface.

\subsection{Comparison without reflection}
Consider first a connected smooth complete manifold $X$ with
exactly two ends as in Proposition~\ref{two}. Designate one
end as positive. Set $a_X=(s(g)/\omega)^{p/N}$. Let $E$ be
a smooth vector field with integrable divergence on $X$, and
denote by $m_+,Q_+$ the mass and normalized outward flux of
the positive end. No relation between the fluxes at the two
ends is assumed.

\begin{prop}[One-sided source inequality]\label{twoslope}
For $0\le c\le1$, if
\[
 R\ge Np|E|^2+2Nc[\divg E]_+,
\]
then
\begin{equation}\label{oneineq}
 m_+\ge cQ_++(1-c^2)a_X/2 .
\end{equation}
For vector fields satisfying \eqref{vecenergy} on $X$ one has
$m_+\ge\F_K(a_X,Q_+)$, interpreted by the maximum formula in \eqref{veck}.
\end{prop}
\begin{proof}
For $0<c<1$ choose $u_0$ and solve \eqref{ueqn} on $X$ with
the indicated end values. The energy estimates used only
\eqref{sob}, integrability and nonnegativity of $R$ and the
asymptotics. Here $u$ is smooth, so apply
Proposition~\ref{two} to $u^{4/p}g$ and use the lower area
factor $w^{2N/p}$ on every separator. This gives \eqref{geo}
with $a_X$. In \eqref{defect} replace both occurrences of
$|\rho_0|$ by $[\divg E]_+$, and $E_0,\rho_0$ otherwise by
$E,\divg E$. The algebra of \eqref{divx} is unchanged. If
$\divg E\le0$ the last summand is nonnegative by $t\ge0$.
For positive divergence use \eqref{htid}. Thus the proof of
\eqref{master} gives \eqref{oneineq}. Use
Proposition~\ref{two} at zero and take a limit of smaller
slopes at one. Orthogonal projection proves the vector version.
\end{proof}

In the reflected construction, positive divergence in one
half is paired with negative divergence in the other. One
therefore cannot simply replace $|\rho|$ by $[\rho]_+$ in
Theorem~\ref{main} using this proposition.

\subsection{The jump condition}
Allow $g$ to be a continuous metric smooth up to both sides of
finitely many pairwise disjoint smooth compact two-sided
interfaces. Suppose there are collar coordinates with
\[
 g=ds^2+h(s),\qquad h(0-)=h(0+),
\]
where the side $s<0$ is called the minus side and $s>0$ the
plus side. On each side $h$ is smooth up to zero. These
conditions are local in the tangential variables, with a
common product collar obtained from the two normal
parametrizations. Let each $E_i$ be smooth up to either side
but allow jumps. Write
\[
 H_\pm=\tfrac12\tr_{h(0)}\partial_s h(0\pm),\qquad
 J_i=E_i^s(0+)-E_i^s(0-).
\]
Both mean curvatures use the direction $\partial_s$. In these
coordinates the singular coefficient of scalar curvature is
$2(H_--H_+)$ by \eqref{gauss}, and that of divergence is
$J_i$. They refer to surface area on the interface. Consider
the condition
\begin{equation}\label{jump}
 H_--H_+\ \ge\ N\sigma_K(J).
\end{equation}
With the sign convention here, changing the choice of side
reverses the normal as well as interchanging the labels and
leaves the geometric inequality unchanged.

\begin{theorem}[Transmission]\label{transmission}
On the two-ended manifold suppose the ordinary scalar
curvature and divergences are integrable, \eqref{vecenergy}
holds off the interfaces and \eqref{jump} holds at each of
them. Assume smooth ends as in \eqref{af}. Then
\[
 m_+\ge\F_K(a_X,Q_+).
\]
On a one-ended exterior with such interior interfaces, smooth
near a compact nonempty boundary with $H_\Sigma\le0$ toward
infinity, the same bound holds with $a$ computed from the
perimeter infimum \eqref{weightedinf}. Equality classification
in Theorem~\ref{multi} concerns smooth exteriors.
\end{theorem}

\begin{proof}
It suffices first to treat the two-ended case. Fix a smooth
positive density $d\mu$ on each interface and use its product
with $\dd s$ in the collar. Write
$\dv_g=j(s,y)\dd s\dd\mu(y)$. We use vector densities
$P_i=j E_i$, with the tangential vectors identified by the
product structure. If $\divg_\mu$ denotes divergence for the
density $\mu$ on the slice, then
\begin{equation}\label{density}
 j\divg_g E_i=\partial_s P_i^s+\divg_\mu P_i^\top .
\end{equation}
This representation removes derivatives of the smoothed
volume density from the numerator.

Convolve $h$ and $P_i$ in $s$ with the same even kernel
$\varphi_\eps$ as in Proposition~\ref{seam}. Use them unchanged
outside $|s|<2\eps$, letting the smoothed values agree with the
convolutions for $|s|\le\eps$ and taking a smooth convex
interpolation on the two intervening annuli by a fixed rescaled
cutoff. Denote the metric, volume coefficient and fields by
$g_\eps,j_\eps,E_{i,\eps}=P_{i,\eps}/j_\eps$. All these objects
are smooth. The new metric is uniformly relatively close to
$g$ and its first derivatives are uniformly bounded. To check
the patching estimates, on $\eps\le|s|\le2\eps$ the kernel
sees only one smooth side except possibly a null endpoint.
For either $h$ or $P_i$ the convolution error is $O(\eps^2)$
and its first derivative is $O(\eps)$ there, by Taylor's
theorem and evenness. Thus two derivatives of the cutoff cost
only a bounded error in the metric and one derivative costs
only a bounded error in the vector density. The fields are
uniformly bounded on these collars even if they have tangential
jumps.

On the central collar the regular terms in \eqref{gauss}
are uniformly bounded except for the second normal derivative.
Its singular coefficient before convolution is
$h'(0+)-h'(0-)$. Since $h_\eps^{-1}=h(0)^{-1}+O(\eps)$
on the kernel support, contracting gives
\begin{equation}\label{singR}
 R_{g_\eps}=2(H_--H_+)\varphi_\eps(s)+O(1).
\end{equation}
Likewise the singular part of the numerator in \eqref{density}
is $j(0,y)J_i(y)\delta_0$. Tangential divergence stays bounded.
Since $j_\eps=j(0,y)+O(\eps)$ there,
\begin{equation}\label{singrho}
 \rho_\eps=J(y)\varphi_\eps(s)+O(1).
\end{equation}
The errors are uniform over the compact interfaces. The support
function is positively homogeneous and $1$-Lipschitz since
$K\subset\overline B_1$. Equations \eqref{jump}--\eqref{singrho}
therefore show that the negative part of
\[
 R_{g_\eps}-Np\sum_i|E_{i,\eps}|^2
                  -2N\sigma_K(\rho_\eps)
\]
is uniformly bounded and supported in the $2\eps$ collars.
Only the negative part has been estimated. Neither separate
singular coefficient has to be small.

Take a nonnegative smooth $W_\eps$ equal to a sufficiently
large constant on the $2\eps$ collars, supported on the
$3\eps$ collars and bounded by that same constant, so that
addition of $AW_\eps$ removes this deficit. As in
Lemma~\ref{repair} solve
$-\Delta_{g_\eps}\psi_\eps=W_\eps\psi_\eps$ with
$\psi_\eps-1\in\D$. The proof of that lemma uses only
smallness of $W_\eps$ and the fixed ends, and gives
$\psi_\eps\ge1$ with mass changes tending to zero. Put
\begin{equation}\label{repairfields}
 \bar g_\eps=\psi_\eps^{4/p}g_\eps,\qquad
 \bar E_{i,\eps}=\psi_\eps^{-2n/p}E_{i,\eps}.
\end{equation}
The flux forms are unchanged by this conformal correction:
the volume form gains precisely the inverse of the factor on
the field. The scalar curvature is
$\psi_\eps^{-4/p}(R_{g_\eps}+AW_\eps)$. Each squared norm
is multiplied by $\psi_\eps^{-4N/p}$ and each divergence by
$\psi_\eps^{-2n/p}$. Both decrease by at least the scalar
factor since $\psi_\eps\ge1$. By homogeneity the repaired
smooth data satisfy \eqref{vecenergy} everywhere. Their scalar
curvature and divergences are integrable for each $\eps$.
Flux at infinity is unchanged from the original data since
the first smoothing was compactly supported.

All separator areas of $g_\eps$ are bounded below by their
original values times $1-o(1)$, and the repair increases them.
Apply Proposition~\ref{twoslope} at every fixed $b\in K$,
using its projected field and slope $|b|$. The area coefficient
is nonnegative. Let $\eps\to0$ and then maximize over $K$.
This proves the first assertion.

For the second, double across $\Sigma$ and use negative
reflection of the fields. At the new seam $J=0$ and
$H_--H_+=-2H_\Sigma\ge0$. On the reflected copies of the
old interfaces, isometry and field reversal preserve the
hypothesis since $\sigma_K$ is even. The folding lower bound
of Lemma~\ref{fold} uses only continuity of the metric, the
matching of the two copies and coarea. Thus $s(g_0)\ge\Acal$,
which suffices since every supporting area coefficient is
nonnegative. This completes the proof.
\end{proof}

\subsection{A spherical interface as a sign check}
Suppose the two one-sided metrics in \eqref{radial} have the
same interface area radius $r_s$, but radial coefficients
$F_-$ and $F_+$ there, both positive. Use distance on either
side increasing with radius and take constant fluxes $q_-$
and $q_+$. Then \eqref{jump} reads
\[
 r_s^p(\sqrt{F_-}-\sqrt{F_+})\ge
               \sigma_K(q_+-q_-).
\]
If equality holds, writing $d=\sigma_K(q_+-q_-)$,
write $M_+,M_-$ for the two radial masses. Then
\[
 M_+-M_-=\frac{r_s^p}{2}(F_--F_+)
      =d\sqrt{F_-}-\frac{d^2}{2r_s^p}.
\]
This formula requires $d<r_s^p\sqrt{F_-}$ so that the new
outward derivative stays positive. At a distant interface
with fixed inner mass and fixed jump of charge the right side
tends to $d$. Thus the distributional jump calculation and
the smooth-shell construction give the same limiting cost.
The negative second term at finite radius is compatible with
the factor $\sqrt F$ in \eqref{radineq}.

\section{Charges at fixed mass}\label{dual}

The projection formula has an inverse interpretation. For
fixed $a>0$ and a mass budget $m_0\ge a/2$, define
\[
 \mathcal Q(a,m_0)=
 \bigcap_{b\in K}
 \big\{Q\in\R^l\mid b\cdot Q\le m_0-(1-|b|^2)a/2\big\}.
\]
It is a closed convex set. It describes the closed sublevel
set of the optimal mass, but minimizing exteriors may fail to
exist at a point of this set.

\begin{cor}\label{budget}
For $m_0>a/2$ the closure of the charges realizable by smooth
exteriors at mass exactly $m_0$ is $\mathcal Q(a,m_0)$.
A point of that set is realizable precisely if either
$\F_K(a,Q)<m_0$, or $Q/a\in K$ and $|Q|<a$. At $m_0=a/2$
the only realized charge is zero. In all cases
\[
 \{v:Q+tv\in\mathcal Q(a,m_0)
        \text{ for all }Q\in\mathcal Q(a,m_0),\ t\ge0\}
       =(\operatorname{span}K)^\perp .
\]
\end{cor}
\begin{proof}
The realization criterion is Theorem~\ref{multi}. If
$m_0>a/2$ and $\F_K(a,Q)=m_0$, convexity in $Q$ gives
\[
 \F_K(a,(1-\eps)Q)\le(1-\eps)m_0+\eps a/2<m_0
\]
for $0<\eps<1$. All the approximating charges are realizable
at mass exactly $m_0$. At $m_0=a/2$ the lower bound and
Proposition~\ref{zero} on the reduced exterior force zero
charge. Finally a direction of recession satisfies $b\cdot
v\le0$ for every $b\in K$ and conversely. Symmetry makes all
these pairings zero.
\end{proof}

For a single field and $0<\lambda\le1$, set
$m_\lambda=a(1+\lambda^2)/2$. The largest absolute charge
in the sublevel set is
\[
 \begin{cases}
 \sqrt{a(2m_0-a)},&a/2\le m_0\le m_\lambda,\\
 (m_0-(1-\lambda^2)a/2)/\lambda,&m_0\ge m_\lambda .
 \end{cases}
\]
For $m_0>m_\lambda$ it is a supremum only. At the transition
it is attained exactly for $\lambda<1$. At unit cost this
distinguishes equality in the area estimate from saturation
of the mass--charge inequality. The former is realized by
nonextreme Reissner--Nordstr\"om exteriors. The latter would
require the positive lower bound in \eqref{endpoint} to vanish.

\end{document}